\documentclass[11pt,letterpaper]{article}
\usepackage{fullpage}
\usepackage{amsmath,amssymb,amsthm,mathtools,enumitem,booktabs,needspace}
\usepackage{lmodern}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{xcolor}
\usepackage[final]{microtype}
\usepackage{newtxtext}
\usepackage[unicode,colorlinks=true,citecolor=blue,pagebackref=true]{hyperref}
\renewcommand*{\backrefalt}[4]{%
  \ifcase#1\relax
  \or (Cited on page~#2.)%
  \else (Cited on pages~#2.)%
  \fi}
\hypersetup{pdftitle={EFI Pairs from Weak EFI Pairs},pdflang={en},bookmarksnumbered=true}
\newtheoremstyle{result}{\topsep}{\topsep}{\itshape}{}{\bfseries}{.}{ }%
 {\thmname{#1}\thmnumber{ #2}\thmnote{ (#3)}}
\newtheoremstyle{paperclaim}{\topsep}{\topsep}{}{}{}{.}{ }%
 {\textit{\thmname{#1}}\thmnumber{ #2}\thmnote{ (#3)}}
\theoremstyle{result}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{paperclaim}
\newtheorem{claim}[theorem]{Claim}

\AtBeginDocument{\vspace*{2em}}

\setlist[itemize]{leftmargin=1.6em,itemsep=2pt,topsep=4pt,parsep=1pt}
\setlist[enumerate]{leftmargin=2em,itemsep=2pt,topsep=4pt,parsep=1pt}
\allowdisplaybreaks[2]

\newcommand{\API}{\mathsf{API}}
\newcommand{\PI}{\mathsf{ProjImp}}

\newtheorem{subclaim}{Subclaim}
\newcommand{\scl}[1]{Subclaim~\ref{#1}}
\newcommand{\psubclaim}[1]{\par\Needspace{7\baselineskip}%
  \pdfbookmark[3]{Proof of Subclaim \ref*{#1}}{proof-#1}%
  \begin{proof}[Proof of \scl{#1}]}
\newcommand{\Gen}{\mathsf{Gen}}
\newcommand{\cD}{\mathcal D}
\newcommand{\cA}{\mathcal A}
\newcommand{\TD}{\operatorname{TD}}
\newcommand{\Adv}{\operatorname{Adv}}
\newcommand{\negl}{\operatorname{negl}}
\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Ec}{\E_c}
\newcommand{\EU}{\E_{U_E,U_R}}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\prj}[1]{\ket{#1}\!\bra{#1}}
\newcommand{\vv}{\ket{v_i}}
\newcommand{\bb}[2]{\begin{pmatrix}#1\\#2\end{pmatrix}}
\newcommand{\ff}[1]{\lVert #1\rVert_{\rm F}^2}
\newcommand{\nf}[1]{\lVert #1\rVert_{\rm F}}
\newcommand{\op}[1]{\lVert #1\rVert}
\newcommand{\RR}{\mathcal R}
\newcommand{\EE}{\mathcal E}
\newcommand{\CC}{\mathcal C}
\newcommand{\YY}{\mathcal Y}
\newcommand{\Ez}{\mathsf E_{z_E}}
\newcommand{\MM}{\widetilde M}
\newcommand{\Qt}{\widetilde Q}
\newcommand{\st}{\widetilde\sigma}
\newcommand{\SWAP}{\mathsf{SWAP}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\newcommand{\paperauthor}{Taiga Hiroka}
\hypersetup{pdfauthor={\paperauthor}}
\begin{document}
\pdfbookmark[1]{EFI Pairs from Weak EFI Pairs}{title}
\begingroup\centering
  {\LARGE\bfseries EFI Pairs from Weak EFI Pairs\par}
  \vspace{1.2em}
  {\large \paperauthor\par}
  \vspace{.25em}
  {\small Yukawa Institute for Theoretical Physics, Kyoto University, Kyoto, Japan\par}
  {\small \hypersetup{urlcolor=black}\href{mailto:taiga.hiroka@yukawa.kyoto-u.ac.jp}{\nolinkurl{taiga.hiroka@yukawa.kyoto-u.ac.jp}}\par}
\endgroup

\begin{abstract}
In classical cryptography, Naor and Rothblum (ICML 2006) showed that an
inverse-polynomial gap between statistical and computational distinguishability
for efficiently samplable distributions suffices for the existence of one-way
functions. In this work, we establish a quantum analogue of their result.

We show that the existence of weak EFI pairs is equivalent to the existence of
EFI pairs. More precisely, suppose that there exist two efficiently generated
quantum states whose trace distance exceeds the distinguishing advantage of every
efficient quantum algorithm by an inverse-polynomial amount. We construct two
efficiently generated quantum states that are computationally indistinguishable
and have trace distance exactly one.

Our main technical contribution is a transformation that amplifies the trace
distance to one while retaining an inverse-polynomial gap between statistical
and computational distinguishability. The quantum XOR lemma of Bostanci, Qian,
Spooner, and Yuen (STOC 2024) then yields an EFI pair without any loss in
statistical distance.

Our result holds in both the uniform and nonuniform settings, including against
adversaries with polynomial-size quantum advice, and naturally extends to the
infinitely-often setting.
\end{abstract}

\section{Introduction}\label{sec:intro}

One of the most fundamental results in classical cryptography is the
equivalence between the existence of one-way functions (OWFs) and the
existence of a pair of efficiently samplable distributions that are
statistically far but computationally indistinguishable, known as an
\emph{EFID pair}~\cite{Gol90,HILL99}. In fact, Naor and
Rothblum~\cite{NR06} showed that a much weaker condition suffices for the
existence of OWFs. Namely, it suffices that there exists an inverse-polynomial
gap between the statistical distance of two efficiently samplable
distributions and the distinguishing advantage of any efficient algorithm.

In quantum cryptography, Brakerski, Canetti, and Qian~\cite{BCQ23}
introduced the quantum analogue of EFID pairs, called \emph{EFI pairs}.
An EFI pair consists of two efficiently generated quantum states that are
statistically far but computationally indistinguishable. They showed that
the existence of EFI pairs is equivalent to the existence of several
fundamental cryptographic primitives, including quantum commitments,
oblivious transfer, and secure multiparty computation. These equivalences
suggest that EFI pairs play a role in quantum cryptography analogous to
that of OWFs in classical cryptography.

It is therefore natural to ask whether the result of Naor and Rothblum
extends to the quantum setting.
\begin{quote}
\itshape
Does an inverse-polynomial gap between statistical and computational
distinguishability suffice for the existence of EFI pairs?
\end{quote}

More formally, let $(\rho_0,\rho_1)$ be a pair of efficiently generated
quantum states, where we omit the dependence on the security parameter
$\lambda$. Let
\[
 \TD(\rho_0,\rho_1):=\tfrac12\op{\rho_0-\rho_1}_1
\]
denote their trace distance, and let
\[
 \Adv_{\cD}(\rho_0,\rho_1)
 :=\bigl|\Pr[\cD(\rho_0)=0]-\Pr[\cD(\rho_1)=0]\bigr|
\]
denote the distinguishing advantage of an algorithm $\cD$.

We say that $(\rho_0,\rho_1)$ is a \emph{weak EFI pair} if there exists a
polynomial $p$ such that, for every quantum polynomial-time (QPT)
distinguisher $\cD$ and all sufficiently large $\lambda$,
\[
 \TD(\rho_0,\rho_1)-\Adv_{\cD}(\rho_0,\rho_1)\geq\frac1{p(\lambda)}.
\]

Previous works established that weak EFI pairs imply EFI pairs in certain
parameter regimes~\cite{BQSY24,CCC25}. In particular, Bostanci, Qian,
Spooner, and Yuen~\cite[Corollary~8.8]{BQSY24} showed that if
\[
 \TD(\rho_0,\rho_1)\geq\alpha,
 \qquad
 \Adv_{\cD}(\rho_0,\rho_1)\leq\beta
\]
for every efficient distinguisher $\cD$, then EFI pairs exist whenever
\[
 \alpha^2-\sqrt{\beta}\geq c
\]
for some positive constant $c$.

However, this condition leaves a substantial gap. For example, even when
\[
 \alpha=\frac12,\qquad \beta=\frac12-\frac1\lambda,
\]
the above result does not imply the existence of EFI pairs.

\paragraph{Our result.}
In this work, we resolve this question affirmatively. Furthermore, our
construction achieves perfect statistical distinguishability.

\begin{theorem}[Informal]\label{thm:informal}
If weak EFI pairs exist, then there exists an efficiently generated pair of
quantum states $(\omega_0,\omega_1)$ satisfying
\[
 \TD(\omega_0,\omega_1)=1
\]
and, for every QPT distinguisher $\cD$,
\[
 \Adv_{\cD}(\omega_0,\omega_1)\leq\negl(\lambda).
\]
\end{theorem}

Our result holds for uniform QPT distinguishers, as well as for nonuniform
polynomial-size quantum circuits with polynomial-size classical or quantum
advice. In each case, the construction preserves the corresponding security
model.

Consequently, the following three statements are equivalent.
\begin{enumerate}
 \item Weak EFI pairs exist.
 \item EFI pairs exist.
 \item EFI pairs with orthogonal supports exist.
\end{enumerate}
Our result also naturally extends to the infinitely-often setting.
Here the infinite set of security parameters on which the gap holds may
depend on the distinguisher. The reduction in Section~\ref{sec:amp}
can choose whether to complement the distinguisher's output at each
length by testing it on a fresh sample with a known, uniformly random
bit. For advantage $1-\epsilon$, this selects the better convention
with probability $1-\epsilon/2$. The final XOR step also applies in this
setting~\cite[discussion following Proposition~5.10]{CCGJ26}.

\subsection{Concurrent Work}\label{sec:concurrent-work}

In concurrent and independent work, Chen~\cite{Chen26} also establishes
the equivalence between weak EFI pairs and EFI pairs in the uniform
setting.

Both constructions first transform a weak EFI pair into another weak EFI
pair to which the quantum XOR lemma of Bostanci et al.~\cite{BQSY24}
can be applied. The two constructions differ substantially in how they
achieve this transformation.

Chen~\cite{Chen26} establishes statistical farness through a decoding
argument, obtaining an intermediate pair whose trace distance is
inverse-polynomially close to one. After applying the XOR lemma, Chen
takes a tensor power of the resulting pair to achieve a final trace
distance of at least $1-\exp(-\Omega(\lambda))$.

Our construction directly produces an intermediate pair with orthogonal
supports. Since the $k$-fold XOR maps trace distance $d$ to $d^k$,
the resulting EFI pair retains trace distance exactly one, achieving
perfect statistical distinguishability.
\subsection{Related Work}\label{sec:related-work}

\paragraph{Weak EFI pairs.}
Several recent works have considered weak variants of EFI pairs in
different contexts. Bostanci et al.~\cite{BQSY24} established a quantum
parallel repetition theorem and obtained amplification results for EFI
pairs as an application. Cavalar et al.~\cite{CCC25} used weak EFI pairs
to establish a meta-complexity characterization of minimal quantum
cryptography. Cavalar et al.~\cite{CGG25} introduced an infinitely-often
nonuniform variant of weak EFI pairs in their study of quantum state
verification. More recently, Cavalar et al.~\cite{CCGJ26} established
an amplification result for weak EFI pairs with sufficiently large trace
distance in their study of the complexity of classical shadows.

\paragraph{Quantum state verification.}
Cavalar et al.~\cite[Theorem~1.7]{CGG25} studied the computational complexity
of verifying efficiently generated quantum states. In particular, they
established the following implications.
\[
 \begin{aligned}
 &\text{Infinitely-often EFI pairs exist}\\
 &\quad\Longrightarrow
 \text{There exists a QPT-generatable mixed state that is hard to verify}\\
 &\quad\Longrightarrow
 \text{Infinitely-often weak nonuniform EFI pairs exist.}
 \end{aligned}
\]
Here, verification refers to verification with adaptive soundness, and
nonuniform EFI pairs refer to their formulation in which both the state
generator and the distinguisher receive the same logarithmic-length
classical advice.

Our amplification theorem, together with the robust combiner for EFI
pairs of Hiroka, Kitagawa, Nishimaki, and Yamakawa~\cite{HKNY24}, closes
the gap between these two implications. In particular, since the advice
has logarithmic length, there are only polynomially many possible advice
strings. We can apply our construction to each candidate and combine the
resulting pairs by taking their XOR. The two states have orthogonal
supports for every candidate, and computational security follows from
the existence of a secure candidate.

Consequently, infinitely-often weak nonuniform EFI pairs with logarithmic
advice are equivalent to infinitely-often EFI pairs. Combined
with~\cite{CGG25}, this yields a characterization of the hardness of
quantum state verification in terms of the existence of infinitely-often
EFI pairs.

\paragraph{Perfect statistical distinguishability and non-interactive commitments.}
In the classical setting, EFID pairs with statistical distance exactly one
are equivalent to perfectly binding non-interactive commitments. Indeed,
given such an EFID pair, one can commit to a bit by sampling from the
corresponding distribution and open the commitment by revealing the
randomness used for sampling. Perfect binding follows from the
disjointness of the supports.

Such commitments can be constructed from injective one-way functions.
Barak, Ong, and Vadhan~\cite{BOV07} also constructed non-interactive
commitments from general one-way functions under an additional
derandomization assumption. Whether general one-way functions alone
suffice remains open to the best of our knowledge.

Moreover, Mahmoody and Pass~\cite{MP12} ruled out fully black-box
constructions of non-interactive commitments from general one-way functions.
Since ordinary EFID pairs can be constructed from one-way functions in a
fully black-box manner~\cite{HILL99}, their result also rules out fully
black-box constructions of EFID pairs with disjoint supports from
ordinary EFID pairs.

In the quantum setting, our result shows that even weak EFI pairs suffice
to construct EFI pairs with orthogonal supports, without any additional
computational assumption. In particular, this yields perfectly binding and
computationally hiding non-interactive quantum commitments through the
standard construction of canonical quantum commitments~\cite{Yan22,BCQ23}.

\section{Preliminaries}\label{sec:prelim}

\paragraph{Notation.}
We write $I$ for the identity, $I_d$ for the identity in dimension $d$, and
$I_R$ for the identity on a register $R$. We omit identity factors on untouched registers.
The computational basis is indexed from zero. We write $\ket0$ for the all-zero state
of a register, $\ket{\pm}=(\ket0\pm\ket1)/\sqrt2$, and $\oplus$ for bitwise addition
modulo two. The gate $\mathsf{CNOT}$ maps $\ket{x,y}$ to $\ket{x,x\oplus y}$ for bits $x,y$.
On two equal-dimensional registers, $\SWAP\ket{x,y}=\ket{y,x}$.
We write $\tr_R$ for the partial trace over $R$ and $\Pi_{\mathrm{out}=b}$ for the
projection onto output bit $b$. We use $\Pr$ and $\E$ for probability and expectation.
For an integer $m\ge1$, a uniform $m$-bit integer ranges from $0$ to $2^m-1$.
For a classical label $c$, $\ket c$ denotes the computational basis state
of its prescribed binary encoding.

For a matrix $B$, write $\overline B$, $B^{\mathsf T}$ and $B^\dagger$ for its entrywise
conjugate, transpose and adjoint in the computational basis. We use the Euclidean norm on vectors and write
\[
 |B|=(B^\dagger B)^{1/2},\quad
 \op B=\max_{\op v=1}\op{Bv},\quad
 \op B_1=\tr|B|,\quad \ff B=\tr(B^\dagger B).
\]
These are the absolute value, operator norm, trace norm and squared Frobenius norm,
respectively. The Frobenius inner product of $B$ and $B^{\prime}$ is $\tr(B^\dagger B^{\prime})$.
If $B=\sum_x x\Pi_x$ is Hermitian, the sum runs over its distinct eigenvalues,
$\Pi_x$ projects onto the $x$-eigenspace, and $g(B)=\sum_x g(x)\Pi_x$.

\paragraph{Circuit model.}
The security parameter is $\lambda$. Generators are uniform quantum polynomial-time
(QPT) circuits on $(1^\lambda,b)$. We use unitary circuits with
fresh zero qubits, reversible classical computation and discarding at the end.
For definiteness, take a common gate set with Hadamard, $\mathsf{CNOT}$,
$\mathsf{NOT}$, Toffoli and $\mathsf T^{\pm1}$, where
$\mathsf T=\operatorname{diag}(1,e^{\mathrm i\pi/4})$ and $\mathrm i^2=-1$.
This set contains inverses and conjugates and implements the controlled gates
used below exactly. Additional controls are combined reversibly into a clean bit.
To control $\mathsf T$, compute the AND of the control and target into a clean bit,
apply $\mathsf T$ to that bit and uncompute. To control the Hadamard $\mathsf H$,
use the single-qubit identities
\[
 \mathsf S=\mathsf T^2,\qquad
 B=(\mathsf S\mathsf H)\mathsf T(\mathsf S\mathsf H)^\dagger,\qquad
 \mathsf H=B(\prj0-\prj1)B^\dagger .
\]
Controlling just the middle phase flip suffices. Implement that controlled
phase gate by conjugating $\mathsf{CNOT}$ by Hadamards on the target.
We fix one model for distinguishers throughout, either uniform QPT, QPT with
polynomial-size classical advice, or QPT with polynomial-size quantum advice.
The advice may depend on $\lambda$ but is independent of the challenge bit.
We suppress $1^\lambda$ in calls and write $\negl(\lambda)$ for a function
eventually smaller in absolute value than every inverse polynomial.

\paragraph{EFI pairs.}
A pair of state ensembles $(\rho_0,\rho_1)$ is efficiently generated if a uniform QPT
algorithm on $(1^\lambda,b)$ outputs $\rho_b=\rho_{b,\lambda}$. For a distinguisher
$\cD$ with a single output bit, write
\[
 \TD(\rho_0,\rho_1)=\tfrac12\op{\rho_0-\rho_1}_1,\qquad
 \Adv_{\cD}(\rho_0,\rho_1)=\bigl|\Pr[\cD(\rho_0)=0]-\Pr[\cD(\rho_1)=0]\bigr|.
\]
An EFI pair~\cite[Definition~3.1]{BCQ23} is efficiently generated, has at least
inverse-polynomial trace distance and has negligible distinguishing advantage
for every efficient $\cD$ in the chosen model.
For weak EFI pairs, one may specify separate bounds on trace distance and
distinguishing advantage~\cite[Definition~3.5]{CCC25}.
In this paper, a \emph{weak EFI pair} is an efficiently generated pair for which
there is an inverse-polynomial gap $\Delta(\lambda)>0$ satisfying
\[
 \forall\,\text{efficient }\cD\quad\exists\,\lambda_0(\cD)\quad
 \forall\,\lambda\ge\lambda_0(\cD),\qquad
 \Adv_{\cD}(\rho_0,\rho_1)\le\TD(\rho_0,\rho_1)-\Delta(\lambda).
\]

\paragraph{Optimal distinguishing advantage.}
Let $X=(\rho_0-\rho_1)/2=\sum_i s_i\prj{v_i}$ be a spectral decomposition.
A binary measurement returns $0$ on $\varrho$
with probability $\tr(B\varrho)$ for some $0\le B\le I$. Since $\tr X=0$,
\[
 \tr(B\rho_0)-\tr(B\rho_1)=2\tr(BX)=2\sum_i s_i\bra{v_i}B\vv
 \le 2\sum_{s_i>0}s_i=\op X_1.
\]
The projection onto the span of the eigenvectors with $s_i>0$ attains equality.
Applying the same bound to $I-B$ bounds $-2\tr(BX)$. Thus the maximum
distinguishing advantage over all binary measurements is the trace distance.

\subsection{Projective implementation of a binary POVM}\label{sec:pi}
A binary positive operator-valued measure (POVM) $\mathcal M=(M_0,M_1)$ consists of two positive semidefinite operators
with $M_0+M_1=I$. On input $\varrho$ it returns bit $b$ with probability
$\tr(M_b\varrho)$. Write
\[
 M_1=\sum_p p\Pi_p,\qquad M_0=I-M_1=\sum_p(1-p)\Pi_p,
\]
where $p$ ranges over the distinct eigenvalues of $M_1$ and $\Pi_p$ projects
onto the entire $p$-eigenspace.

\begin{definition}[Projective implementation {\cite[Definition~3.2 and Lemma~3.3]{Zha20}}]\label{def:pi}
The projective implementation $\PI(\mathcal M)$ measures $\{\Pi_p\}_p$ and reports
the distribution $(1-p,p)$, which we identify with the probability $p\in[0,1]$
of outcome~$1$. Thus
\[
 \Pr[\PI(\mathcal M)(\varrho)=p]=\tr(\Pi_p\varrho).
\]
\end{definition}
Given $p$, draw $b$ from $(1-p,p)$. This recovers the output distribution of $\mathcal M$, since
\[
 \Pr[b=1\mid\varrho]=\sum_p p\,\tr(\Pi_p\varrho)
 =\tr\!\left(\left(\sum_p p\Pi_p\right)\varrho\right)=\tr(M_1\varrho).
\]

\paragraph{Circuit implementation.}
A unitary circuit $U$ with fresh work register $\mathrm{aux}$ initialized to $\ket0_{\rm aux}$
implements $\mathcal M$ if its designated output qubit satisfies
\[
 M_b=(I\otimes\bra0_{\rm aux})U^\dagger\Pi_{\mathrm{out}=b}U(I\otimes\ket0_{\rm aux})
 \qquad (b=0,1).
\]
Since the reduction uses only the estimate, we implement a fixed-length
version of Steps~1--4 of Zhandry's approximate projective
implementation~\cite[Section~6.2]{Zha20}. Appendix~\ref{sec:api}
gives our circuit and proves its output law.

\pdfbookmark[3]{Lemma \ref*{lem:api}. Approximate projective implementation}{apilem}
\begin{lemma}[Approximate projective implementation]\label{lem:api}
Let $U$ implement $\mathcal M$ as above and let $\eta,\delta\in(0,1]$ be rational.
The uniform procedure
\[
 \widehat p\leftarrow\API_{\eta,\delta}[U](\varrho)
\]
uses $U$, $U^\dagger$ and one copy of the joint input $\varrho$, including any
advice. It returns a rational $\widehat p\in[0,1]$ whose law is a mixture
over a random variable $p_\star$ distributed as $\PI(\mathcal M)(\varrho)$,
\begin{equation*}\tag{API.1}\label{eq:api-law}
 \Pr[p_\star=p\mid\varrho]=\tr(\Pi_p\varrho).
\end{equation*}
Given $p_\star=p$, the law of $\widehat p$ depends only on $p,\eta,\delta$ and satisfies
\begin{equation*}\tag{API.2}\label{eq:api-tail}
 \Pr[|\widehat p-p|\ge\eta\mid p_\star=p]\le\delta .
\end{equation*}
The only classical output is $\widehat p$, with numerator and denominator in binary.
It needs no preparation circuit for $\varrho$. The fixed-length coherent circuit
and its inverse have size polynomial in the size of $U$, $1/\eta$, $\log(1/\delta)$ and
the bit lengths of the parameters.
\end{lemma}

\paragraph{Coherent use of the estimator.}
The registers in parentheses form the joint input. Only fresh ancillas of
$U$ belong to $\mathrm{aux}$. Inside a larger circuit we defer measurement and retain
the input, estimate and all work registers. A stored label can coherently select
a circuit from a uniformly implementable family padded to a common size.
We require no guarantee on the residual input state.

\paragraph{Classical postprocessing.}
Use $\widehat p$ as a read-only control to draw $Y$ with mean $h(\widehat p)$.
Since distinct estimates are orthogonal, measuring $\widehat p$ first preserves
the output law. Thus
\[
 \begin{aligned}
 \E[Y\mid\varrho]
 &=\E[h(\widehat p)\mid\varrho]
 =\sum_p \E[h(\widehat p)\mid p_\star=p]\tr(\Pi_p\varrho)\\
 &=\tr\!\left(\left(\sum_p\E[h(\widehat p)\mid p_\star=p]\Pi_p\right)\varrho\right).
 \end{aligned}
\]
If $\tr(\Pi_p\varrho)=0$, we define the conditional law given $p_\star=p$ to be the
estimator's law on the $p$-eigenspace. For $\PI(\mathcal M)$ the mean is
\[
 \sum_p h(p)\tr(\Pi_p\varrho)=\tr\!\left(h(M_1)\varrho\right).
\]

\section{EFI pairs from weak EFI pairs}\label{sec:amp}
\paragraph{The target pair.}
The XOR lemma of Bostanci, Qian, Spooner and Yuen~\cite[Corollary~1.3]{BQSY24}
reduces the problem to generating a pair such that
\begin{equation}\label{eq:goal}
 \TD(\st_0,\st_1)=1,\qquad
 \Adv_{\cD}(\st_0,\st_1)\le 1-\frac1{p(\lambda)}
\end{equation}
for one polynomial $p\ge1$, every efficient $\cD$ and all sufficiently large $\lambda$
depending on $\cD$. Indeed, take $m=\lceil 2\lambda p(\lambda)\rceil$ and sample a
uniform string of length $m$ and parity $b$. The resulting state is
\[
 \omega_b=2^{1-m}\!\!\sum_{\substack{x\in\{0,1\}^m\\x_1\oplus\cdots\oplus x_m=b}}
                       \ \bigotimes_{t=1}^m\st_{x_t}.
\]
Any two strings of opposite parity differ in at least one coordinate,
so $\omega_0\omega_1=0$.
The XOR lemma gives
\[
 \Adv_{\cD}(\omega_0,\omega_1)\le(1-1/p(\lambda))^{m/2}+\negl(\lambda)
 \le e^{-\lambda}+\negl(\lambda).
\]
The XOR reduction preserves uniformity and may use polynomially many copies
of advice~\cite[Remark~2.1]{BQSY24}. Their tensor product is still polynomial-size
advice of the same kind.

\Needspace{7\baselineskip}
\pdfbookmark[2]{Theorem \ref*{thm:amp}}{mainresult}
\begin{theorem}\label{thm:amp}
If a weak EFI pair exists, a uniform QPT generator produces a pair
$(\st_0,\st_1)$ with orthogonal supports and distinguishing advantage bounded
as in~\eqref{eq:goal}, in the same distinguisher model.
\end{theorem}

\begin{proof}
Fix a weak EFI pair $\{\rho_{0,\lambda},\rho_{1,\lambda}\}_{\lambda}$ on $n=n(\lambda)$ qubits with gap $\Delta$.
We use the notation
\begin{equation}\label{eq:weak}
 X=\tfrac12(\rho_0-\rho_1),\quad d=\TD(\rho_0,\rho_1)=\op X_1,\quad
 \Adv_{\cD}(\rho_0,\rho_1)\le d-\Delta .
\end{equation}
Choose an integer-valued polynomial $p_0\ge1/\Delta$ and henceforth set
$\Delta=1/p_0$. We need no estimate of $d$. Set
\begin{equation}\label{eq:params}
 q=2^{\lceil\log_2(n+\lambda+\lceil1/\Delta\rceil)\rceil},\qquad
 \beta=q^{-6},\qquad \epsilon=\beta^4=q^{-24}.
\end{equation}
The number $q$ of scales is a polynomially bounded power of two. Thus $\log_2 q$
bits suffice to sample a uniform scale, and the amplitude ratio $\beta$ is exactly realizable.

\Needspace{12\baselineskip}
\pdfbookmark[2]{Generating the pair}{generator}
\par\addvspace{\baselineskip}\noindent{\large\bfseries Construction of $\Gen(1^\lambda,b)$}\par
\medskip
\noindent
Fix efficient unitary preparations of $\ket{\phi_a}_{ER}$ with
$\tr_E(\prj{\phi_a})=\rho_a$ for $a\in\{0,1\}$, retaining all discarded qubits
in $E$. Pad $E$ and $R$ with zeros to the common dimension
$D=\max\{\dim E,\dim R,q^8 2^q\}$. We use $\rho_a$ and $X$ for their zero
extensions as well. The number of qubits $\log_2 D$ is polynomial in $\lambda$.

\paragraph{A purification of the output.}
We construct a pure state $\ket{\Psi_b}$ on $(F,C,\mathrm{left})$ and
$\mathrm{right}=(F',R')$ such that $\tr_{\rm right}(\prj{\Psi_b})=\sigma_b$.
The label registers are $F,F'$, the flag is $C$, and the data registers are $\mathrm{left},R'$.
We account for preparation failure in~\eqref{eq:actual}.
\begin{enumerate}
\item \emph{Prepare the label registers.}
Let $G=|\mathrm{Cliff}(D)|$, where $\mathrm{Cliff}(D)$ is the Clifford group on
$\log_2 D$ qubits modulo global phase. Fix an efficient indexing~\cite{KS14} and
choose representatives by deterministic circuit synthesis, using $I_D$ for the identity.
Prepare
\[
 \frac{1}{G\sqrt q}\sum_c\ket c_F\ket c_{F'},\qquad
 c=(j,U_E,U_R)\in\{1,\ldots,q\}\times\mathrm{Cliff}(D)^2.
\]
Encode $c$ by $j-1$ and two fixed-width indices. Leave $F'$ untouched. Set
\begin{equation}\label{eq:scale}
 y=\beta^{-4/3}2^j=q^8 2^j,\quad k=\log_2 y,\quad
 N_E=2D/y,\quad N_R=D/y,\quad N=N_E N_R .
\end{equation}
\item \emph{Specify the preparation of $\ket{\zeta_c}$ for Step~3.}
For fixed $c$, start with
\begin{equation}\label{eq:mu}
 \ket\mu=\frac1{\sqrt2}\sum_{a=0}^1\ket a_A\overline{\ket{\phi_a}}_{ER},
 \qquad \ket{\xi_{U_E,U_R}}=(I_A\otimes U_E\otimes\overline{U_R})\ket\mu .
\end{equation}
Split $E=(z_E,u)$ and $R=(r,x)$, where $u,x$ are the low $k-1,k$ bits,
respectively. The high bits $z_E,r$ range over $N_E,N_R$ values. Put $z=(z_E,r)$.
Use bitwise CNOTs from $r$ to a fresh field on the left and from $z_E$ to a
fresh field on the right. Reorder the wires as $\mathrm{left}=(z_E,r,A,u)$ and
$R'=(z_E,r,x)$, using the corresponding copy in each register. The coefficients
$\xi^{(c)}_{z,a,u,x}$ use the split determined by $j$.
\begin{equation}\label{eq:zeta}
 \begin{aligned}
 \ket{\xi_{U_E,U_R}}&=\sum_{z,a,u,x}\xi^{(c)}_{z,a,u,x}
               \ket a_A\ket{z_E,u}_E\ket{r,x}_R\\
 &\longmapsto
 \ket{\zeta_c}=\sum_{z,a,u,x}\xi^{(c)}_{z,a,u,x}
               \ket{z,a,u}_{\rm left}\ket{z,x}_{R'}.
 \end{aligned}
\end{equation}
Both registers have dimension $Ny$. Split $x$ after its first bit to match the fields $(a,u)$.
\Needspace{13\baselineskip}
\item \emph{Prepare the state controlled by the label.}
Let $\SWAP$ exchange $\mathrm{left}$ and $R'$ and put
$\ket{\Phi_j}=(Ny)^{-1/2}\sum_{z,x}\ket{z,x}_{\rm left}\ket{z,x}_{R'}$.
On each data register the isometry $\iota_j$ pads the four fields with leading
zeros to their maximum widths over $j$. We also write $\iota_j$ for $I_C\otimes\iota_j$
on $C,\mathrm{left}$. For each label in $F$, use $C$ to select between the preparation
of $\ket{\Phi_j}$ and the circuit of Step~2 (conjugated and followed by $\SWAP$ for
$b=1$). Pad both data registers. The conditional and joint states are
\begin{equation}\label{eq:psi}
 \begin{aligned}
 \ket{\Psi_{0,c}}&=\frac{\ket0_C\ket{\Phi_j}+\beta\ket1_C\ket{\zeta_c}}{\sqrt{1+\beta^2}},\\
 \ket{\Psi_{1,c}}&=\frac{\ket1_C\ket{\Phi_j}-\beta\ket0_C\SWAP\,\overline{\ket{\zeta_c}}}{\sqrt{1+\beta^2}},\\
 \ket{\Psi_b}&=\frac{1}{G\sqrt q}\sum_c\ket c_F\ket c_{F'}
 (I_C\otimes\iota_j\otimes\iota_j)\ket{\Psi_{b,c}}_{C,\mathrm{left},R'} .
 \end{aligned}
\end{equation}
\end{enumerate}
\paragraph{Output.}
Tracing out $F'$ removes cross terms since $\tr_{F'}(\ket c\bra{c'})=\delta_{c,c'}$.
The padding on $R'$ drops out of its partial trace since $\iota_j^\dagger\iota_j=I$. Thus
\begin{equation}\label{eq:sigma}
 \begin{aligned}
 \sigma_b&=\tr_{\rm right}(\prj{\Psi_b})\\
 &=\frac{1}{qG^2}\sum_c\prj c_F\otimes
 \iota_j\tr_{R'}(\prj{\Psi_{b,c}})\iota_j^\dagger\\
 &=\Ec\!\left[\prj c_F\otimes
 \iota_j\tr_{R'}(\prj{\Psi_{b,c}})\iota_j^\dagger\right],
 \qquad \Ec=\frac1q\sum_{j=1}^q\EU .
 \end{aligned}
\end{equation}
The distinguisher receives $(F,C,\mathrm{left})$. In particular, it learns $c$ from $F$.

\Needspace{9\baselineskip}
\pdfbookmark[2]{Statistical distance and efficient generation}{generation}
\paragraph{Statistical distance.}
Fix $c$. We show that the two conditional outputs in~\eqref{eq:sigma} have
orthogonal supports for every $\ket{\zeta_c}$. For a bipartite pure state with
coefficient matrix $B$ and second register $R'$, we have
\begin{equation}\label{eq:amplitude}
 \ket{\psi}=\sum_{\ell,x}B_{\ell,x}\ket{\ell}\ket x
 \quad\Longrightarrow\quad
 \tr_{R'}(\prj\psi)=\sum_{\ell,\ell',x}B_{\ell,x}\overline{B_{\ell',x}}
 \ket\ell\bra{\ell'}=BB^\dagger .
\end{equation}
Let $M_{\zeta_c}$ be the coefficient matrix of $\ket{\zeta_c}$ and set
$\MM_c=\sqrt N\,M_{\zeta_c}$. The coefficient matrices of $\ket{\Phi_j}$ and
$\SWAP\,\overline{\ket{\zeta_c}}$ are $I/\sqrt{Ny}$ and
$(\overline{M_{\zeta_c}})^{\mathsf T}=M_{\zeta_c}^\dagger$, respectively.
Thus $\ket{\Psi_{b,c}}$ has coefficient matrix $Y_{b,c}$ with rows ordered
by $C=0,1$ and columns indexed by $R'$. By~\eqref{eq:psi}
and~\eqref{eq:amplitude},
\begin{equation}\label{eq:Y}
 \begin{aligned}
 \YY_{0,c}&=\bb{I}{\beta\sqrt y\,\MM_c},\qquad
 \YY_{1,c}=\bb{-\beta\sqrt y\,\MM_c^\dagger}{I},\qquad
 Y_{b,c}=\frac{\YY_{b,c}}{\sqrt{Ny(1+\beta^2)}},\\
 \sigma_b&=\Ec[\prj c_F\otimes\iota_jY_{b,c}Y_{b,c}^\dagger\iota_j^\dagger] .
 \end{aligned}
\end{equation}
The two row blocks contribute opposite terms, giving
\[
 \YY_{0,c}^\dagger\YY_{1,c}=-\beta\sqrt y\,\MM_c^\dagger+\beta\sqrt y\,\MM_c^\dagger=0
 \quad\Longrightarrow\quad Y_{0,c}^\dagger Y_{1,c}=0 .
\]
Since $\iota_j^\dagger\iota_j=I$, the padded matrices satisfy
$(\iota_jY_{0,c})^\dagger(\iota_jY_{1,c})=0$ as well.
Distinct labels are orthogonal in $F$, so $\sigma_0\sigma_1=0$ and $\TD(\sigma_0,\sigma_1)=1$.

\paragraph{Efficient generation.}

Use $\log_2 q$ Hadamards for $j-1$. For each of the two Clifford indices,
prepare a uniform superposition on $\lceil\log_2 G\rceil$ qubits. Compute the
predicate $i<G$ on the index $i$ and measure only the predicate. Each trial
succeeds with probability at least $1/2$ and leaves, on success, the state
\[
 \frac{1}{\sqrt G}\sum_{i=0}^{G-1}\ket i .
\]
Copy the resulting label from $F$ to $F'$ by bitwise CNOTs. All subsequent
operations controlled by $c$ use $F$ coherently.

For $h=6\log_2 q$, start with $\ket+_C$ and $2h$ zero qubits. Apply a Hadamard
to each of those qubits controlled on $C=1$ and test for the all-zero outcome.
\begin{equation}\label{eq:ratio}
 (I\otimes\bra{0^{2h}})\frac{\ket0\ket{0^{2h}}+\ket1\ket+^{\otimes 2h}}{\sqrt2}
 =\frac{\ket0+2^{-h}\ket1}{\sqrt2}
 =\frac{\ket0+\beta\ket1}{\sqrt2}.
\end{equation}

The success probability is $(1+\beta^2)/2$. The normalized control selects
$\ket{\Phi_j}$ on zero and either $\ket{\zeta_c}$ (for $b=0$) or
$\SWAP\,\overline{\ket{\zeta_c}}$ (for $b=1$) on one. Use the gatewise conjugate
of the \emph{same} preparation of $\ket{\zeta_c}$ to preserve its phase relative
to $\ket{\Phi_j}$. For $b=1$, apply $\ket1\bra0-\ket0\bra1$ to $C$.
Perform the two embeddings in~\eqref{eq:psi} by controlled swaps into
zero-padded registers. Uncompute the routing workspace and the Clifford
circuit descriptions before discarding $(F',R')$.

For each Clifford index and for $C$, run $\lambda$ independent trials, recording
success bits coherently. Swap the first success into a fresh register. Every
successful history gives the same pure state there. If all three preparations
succeed, prepend $\ket0$ to $\sigma_b$. Otherwise output $\ket1$ followed by $\ket b$
padded to the same length. This flag is separate from $C$. Discarding the
orthogonal trial histories gives a mixture with failure probability $\delta_{\rm gen}$
independent of $b$, so
\begin{equation}\label{eq:actual}
 \st_b=(1-\delta_{\rm gen})\prj0\otimes\sigma_b+\delta_{\rm gen}\prj1\otimes\prj b,
 \qquad\delta_{\rm gen}\le 3\cdot2^{-\lambda},\qquad\st_0\st_1=0.
\end{equation}
Set $\cD_0(\varrho)=\cD(\prj0\otimes\varrho)$. The failure branch contributes at most $\delta_{\rm gen}$, so
\begin{equation}\label{eq:flag}
 \Adv_{\cD}(\st_0,\st_1)
 \le (1-\delta_{\rm gen})\Adv_{\cD_0}(\sigma_0,\sigma_1)+\delta_{\rm gen} .
\end{equation}

\Needspace{5\baselineskip}
\pdfbookmark[2]{Computational security}{compsec}
\paragraph{Computational security.}
By~\eqref{eq:flag}, we may now work with distinguishers $\cD$ whose input
is $(F,C,\mathrm{left})$ as in~\eqref{eq:sigma}. It suffices to prove, for every
efficient $\cD$ and all sufficiently large $\lambda$,
\begin{equation}\label{eq:security}
 \Adv_{\cD}(\sigma_0,\sigma_1)\le 1-\epsilon .
\end{equation}

\pdfbookmark[2]{Reduction to the weak pair}{reduction}
If~\eqref{eq:security} fails infinitely often, the difference in acceptance
probabilities has the same sign for infinitely many of those values of $\lambda$.
Complementing the output of $\cD$ if needed, we obtain
\begin{equation}\label{eq:D}
 \Pr[\cD(\sigma_0)=0]-\Pr[\cD(\sigma_1)=0]\ge 1-\epsilon
\end{equation}
for infinitely many $\lambda$. On those lengths our reduction $\cA$ will satisfy
\begin{equation}\label{eq:target}
 d-\Adv_{\cA}(\rho_0,\rho_1)\le 2^{n+1-q}+2727q^{-2}=o(\Delta).
\end{equation}

\Needspace{12\baselineskip}
\pdfbookmark[2]{Construction of the distinguisher}{construction}
\par\addvspace{\baselineskip}\noindent{\large\bfseries Construction of $\cA$}\par
\medskip
\noindent
We now describe the construction of the reduction algorithm $\cA$. Recall that,
given an efficient distinguisher $\cD$ satisfying~\eqref{eq:D}, our goal is to
construct an efficient distinguisher $\cA$ satisfying~\eqref{eq:target}.

To construct $\cA$, we first introduce two subroutines, $\mathsf{Test}_c$
(Algorithm~1) and $\mathsf{Inner}$ (Algorithm~2). We then construct $\cA$
(Algorithm~3) using these subroutines. More specifically,
\begin{itemize}
\item \textbf{Algorithm~1.} For each fixed label $c=(j,U_E,U_R)$, we construct
a binary measurement $\mathsf{Test}_c$ using the distinguisher $\cD$.
\item \textbf{Algorithm~2.} We construct a binary measurement $\mathsf{Inner}$
by preparing a superposition over the labels $c$ and applying the approximate
projective implementation of $\mathsf{Test}_c$ given by Lemma~\ref{lem:api}.
\item \textbf{Algorithm~3.} Given one copy of $\rho_b$, we apply the approximate
projective implementation of $\mathsf{Inner}$ given by Lemma~\ref{lem:api}
and use the resulting estimate to guess $b$.
\end{itemize}
Before describing these algorithms, we introduce the notation and register
conventions used throughout their construction.

\paragraph{Notation and register conventions.}
We use the parameters defined in~\eqref{eq:params} and the same register widths
and zero padding as in the construction of $\Gen$. Write $[q]=\{1,\ldots,q\}$.

Recall that the input registers of $\cD$ in the construction of $\sigma_b$
in~\eqref{eq:sigma} are
\[
 (F,C,\mathrm{left}),\qquad
 \mathrm{left}=(z_E,r,A,u).
\]
Since our reduction uses $\cD$ coherently, we fix a unitary implementation
$U_{\cD}$ of $\cD$ acting on registers
\[
 \underbrace{(F,C,\mathrm{left})}_{\text{input state}},
 \quad
 \underbrace{\mathrm{work}}_{\text{workspace}},
 \quad
 \underbrace{\mathrm{adv}}_{\text{advice}}.
\]
Here, $F$ holds the classical label $c$, and $\mathrm{adv}$ holds the advice
state $\kappa_{\cD}$ of $\cD$. Classical advice is represented by a
computational basis state. In the uniform setting, $\mathrm{adv}$ is empty.
We denote the output qubit of $U_{\cD}$ by $\mathrm{out}$. If $\cD$ uses a
separate output qubit, we include it in $\mathrm{work}$.

In addition to these registers, Algorithm~2 uses two auxiliary registers,
$\mathrm{label}$ and $\mathrm{rec}$, to retain the values of $c$ and
$z=(z_E,r)$, respectively. In particular, $\mathrm{label}$ and $F$ are
distinct registers. Algorithm~2 prepares $c$ in $\mathrm{label}$, and
Algorithm~1 writes $c$ into $F$ by performing
\[
 \ket c_{\mathrm{label}}\ket w_F
 \longmapsto
 \ket c_{\mathrm{label}}\ket{w\oplus c}_F
\]
before applying $U_{\cD}$.

To apply Lemma~\ref{lem:api} to Algorithms~1 and~2, we describe both algorithms
as unitary circuits, denoted by
\[
 U_{\mathsf{Test}_c}
 \qquad\text{and}\qquad
 U_{\mathsf{Inner}},
\]
respectively. Their designated output qubits are $t_1$ and $t_2$, respectively.
Both circuits generate uniform random bits using Hadamard gates and retain
all random coins, measurement records, and intermediate results.

The registers $F,\mathrm{work},\mathrm{adv}$ are initialized once in Algorithm~3
and are subsequently treated as input registers of Algorithms~1 and~2.
Accordingly, we specify the actions of Algorithms~1 and~2 on arbitrary joint
states of their input registers.

\Needspace{10\baselineskip}
\begingroup
\setlength{\abovedisplayskip}{6pt plus 1pt minus 1pt}
\setlength{\belowdisplayskip}{6pt plus 1pt minus 1pt}
\setlength{\abovedisplayshortskip}{3pt plus 1pt minus 1pt}
\setlength{\belowdisplayshortskip}{4pt plus 1pt minus 1pt}
\pdfbookmark[3]{1. The binary measurement for fixed c}{testcircuit}
\paragraph{Algorithm 1. $\mathsf{Test}_c(F,C,\mathrm{left},\mathrm{work},\mathrm{adv})\to\{0,1\}$.}
Fix $c=(j,U_E,U_R)$. Let $\ket{\psi}$ be an arbitrary input state on registers
\[
 (F,C,\mathrm{left},\mathrm{work},\mathrm{adv}),
 \qquad
 \mathrm{left}=(z_E,r,A,u).
\]
Let $U_{\cD}$ be the unitary implementation of $\cD$, and let $\mathrm{out}$
denote its output qubit. All fresh qubits are initialized to $\ket0$.

\begin{enumerate}[wide=0pt,label=\textbf{Step~\arabic*.},ref=\arabic*,itemsep=5pt]
\item Define
\begin{equation}\label{eq:unitary}
 \mathsf{add}_c\ket w_F\coloneqq\ket{w\oplus c}_F,\qquad
 U_{\cD,c}\coloneqq U_{\cD}(\mathsf{add}_c\otimes I).
\end{equation}
Perform
\[
 \begin{aligned}
 \ket{\psi}
 &\xrightarrow{\mathsf{add}_c}(\mathsf{add}_c\otimes I)\ket{\psi}\\
 &\xrightarrow{U_{\cD}}U_{\cD,c}\ket{\psi}.
 \end{aligned}
\]

\Needspace{11\baselineskip}
\item Append a fresh qubit $d'$. For $d\in\{0,1\}$, let
\[
 \Pi_{\mathrm{out}=d}\coloneqq\prj d_{\mathrm{out}}\otimes I.
\]
Perform
\[
 \begin{aligned}
 &\ket0_{d'} U_{\cD,c}\ket{\psi}\\[2pt]
 &\xrightarrow{\mathsf{CNOT}_{\mathrm{out}\to d'}}
 \begin{aligned}
 &\ket0_{d'}\Pi_{\mathrm{out}=0} U_{\cD,c}\ket{\psi}\\
 +{}&\ket1_{d'}\Pi_{\mathrm{out}=1} U_{\cD,c}\ket{\psi}
 \end{aligned}\\[4pt]
 &\xrightarrow{U_{\cD,c}^{\dagger}}
 \begin{aligned}
 &\ket0_{d'}U_{\cD,c}^{\dagger}\Pi_{\mathrm{out}=0}U_{\cD,c}\ket{\psi}\\
 +{}&\ket1_{d'}U_{\cD,c}^{\dagger}\Pi_{\mathrm{out}=1}U_{\cD,c}\ket{\psi}.
 \end{aligned}
 \end{aligned}
\]

\item For each $d\in\{0,1\}$, write
\[
 U_{\cD,c}^{\dagger}\Pi_{\mathrm{out}=d}U_{\cD,c}\ket{\psi}
 =\sum_{h,a\in\{0,1\}}\ket{h,a}_{C,A}\ket{\psi_{d,h,a}},
\]
where $\ket{\psi_{d,h,a}}$ are unnormalized vectors on the remaining registers.

Append fresh qubits $\gamma,a'$ and perform
\[
 \begin{aligned}
 &\sum\nolimits_{d,h,a}\ket{d,0,0}_{d',\gamma,a'}\ket{h,a}_{C,A}\ket{\psi_{d,h,a}}\\[2pt]
 &\xrightarrow{\mathsf{CNOT}_{C\to\gamma}}
 \sum\nolimits_{d,h,a}\ket{d,h,0}_{d',\gamma,a'}\ket{h,a}_{C,A}\ket{\psi_{d,h,a}}\\[2pt]
 &\xrightarrow{\mathsf{CNOT}_{A\to a'}}
 \sum\nolimits_{d,h,a}\ket{d,h,a}_{d',\gamma,a'}\ket{h,a}_{C,A}\ket{\psi_{d,h,a}}.
 \end{aligned}
\]

\item\label{step:test-output} Append fresh qubits $e,t_1$ and perform
\[
 \begin{aligned}
 &\sum\nolimits_{d,h,a}\ket{d,h,a}_{d',\gamma,a'}\ket{h,a}_{C,A}
 \ket{\psi_{d,h,a}}\ket{0,0}_{e,t_1}\\[2pt]
 &\xrightarrow{\mathsf H_e}
 \sum\nolimits_{d,h,a}\ket{d,h,a}_{d',\gamma,a'}\ket{h,a}_{C,A}
 \ket{\psi_{d,h,a}}\ket+_e\ket0_{t_1}\\[2pt]
 &\xrightarrow{\mathsf{NOT}_{t_1}}
 \sum\nolimits_{d,h,a}\ket{d,h,a}_{d',\gamma,a'}\ket{h,a}_{C,A}
 \ket{\psi_{d,h,a}}\ket+_e\ket1_{t_1}.
 \end{aligned}
\]
Conditioned coherently on $(d',\gamma)$, apply
\[
 \begin{cases}
 \mathsf{CNOT}_{a'\to t_1} &\text{if }(d',\gamma)=(0,1),\\
 \mathsf{CNOT}_{e\to t_1} &\text{otherwise}.
 \end{cases}
\]
This gives
\[
 \begin{aligned}
 &\ket{0,1,0}_{d',\gamma,a'}\ket{1,0}_{C,A}\ket{\psi_{0,1,0}}
 \ket+_e\ket1_{t_1}\\[2pt]
 +{}&\ket{0,1,1}_{d',\gamma,a'}\ket{1,1}_{C,A}\ket{\psi_{0,1,1}}
 \ket+_e\ket0_{t_1}\\[2pt]
 +{}&\sum_a\ket{0,0,a}_{d',\gamma,a'}\ket{0,a}_{C,A}\ket{\psi_{0,0,a}}
 \frac{\ket{0,1}_{e,t_1}+\ket{1,0}_{e,t_1}}{\sqrt2}\\[2pt]
 +{}&\sum_{h,a}\ket{1,h,a}_{d',\gamma,a'}\ket{h,a}_{C,A}\ket{\psi_{1,h,a}}
 \frac{\ket{0,1}_{e,t_1}+\ket{1,0}_{e,t_1}}{\sqrt2}.
 \end{aligned}
\]
\end{enumerate}
Designate $t_1$ as the output qubit and retain all registers without measurement.
Denote the resulting unitary circuit by $U_{\mathsf{Test}_c}$.\par
\endgroup

\Needspace{14\baselineskip}
\begingroup
\setlength{\abovedisplayskip}{7pt plus 1pt minus 1pt}
\setlength{\belowdisplayskip}{7pt plus 1pt minus 1pt}
\setlength{\abovedisplayshortskip}{3pt plus 1pt minus 1pt}
\setlength{\belowdisplayshortskip}{4pt plus 1pt minus 1pt}
\pdfbookmark[3]{2. The measurement used by the distinguisher}{innercircuit}
\paragraph{Algorithm 2. $\mathsf{Inner}(R,F,\mathrm{work},\mathrm{adv})\to\{0,1\}$.}
Let $\ket{\psi}$ be an arbitrary input state on registers
\[
 (R,F,\mathrm{work},\mathrm{adv}),
\]
where $R$ has dimension $D$. Set
\[
 \ell=\lambda+4\log_2 q+4.
\]
All fresh qubits are initialized to $\ket0$. Zero padding and identity
operators on untouched registers are implicit in the following displays.

\begin{enumerate}[wide=0pt,label=\textbf{Step~\arabic*.},ref=\arabic*,itemsep=6pt]
\item Let
\[
 \mathcal C=[q]\times\mathrm{Cliff}(D)\times\mathrm{Cliff}(D).
\]
Prepare the state
\[
 \frac1{\sqrt{|\mathcal C|}}
 \sum_{(j,U_E,U_R)\in\mathcal C}
 \ket{j,U_E,U_R}_{\mathrm{label}}
 \ket{\psi}.
\]
In what follows, write $c=(j,U_E,U_R)$. All operations depending on $c$ are
coherently controlled by $\mathrm{label}$.

\item Write $R=(r,a,u)$ and $z=(z_E,r)$, where $(a,u)$ consists of the low $k$ bits of
$R$, with $a$ being the first of these bits.

Perform
\[
 \begin{aligned}
 &\frac1{\sqrt{|\mathcal C|}}
 \sum_c
 \ket c_{\mathrm{label}}\ket{\psi}\\[6pt]
 &\xrightarrow{\text{controlled-}U_R}
 \frac1{\sqrt{|\mathcal C|}}
 \sum_c\sum_{r,a,u}
 \ket c_{\mathrm{label}}
 \ket{r,a,u}_R
 \ket{\psi^{(c)}_{r,a,u}}\\[6pt]
 &\xrightarrow{\text{append }C,z_E,\mathrm{rec}}\\[3pt]
 &\frac1{\sqrt{|\mathcal C|}}
 \sum_c\sum_{r,a,u}
 \ket c_{\mathrm{label}}
 \ket0_{\mathrm{rec}}
 \ket0_C
 \ket0_{z_E}
 \ket{r,a,u}_R
 \ket{\psi^{(c)}_{r,a,u}}\\[6pt]
 &\xrightarrow{H_{z_E}^{\otimes\log_2 N_E},\,\mathsf{SWAPs}}\\[3pt]
 &\frac1{\sqrt{|\mathcal C|}}
 \sum_c\frac1{\sqrt{N_E}}
 \sum_{z,a,u}
 \ket c_{\mathrm{label}}
 \ket0_{\mathrm{rec}}
 \ket0_C
 \ket{z,a,u}_{\mathrm{left}}
 \ket{\psi^{(c)}_{r,a,u}}\\[6pt]
 &\xrightarrow{\mathsf{CNOT}_{(z_E,r)\to\mathrm{rec}}}\\[3pt]
 &\frac1{\sqrt{|\mathcal C|}}
 \sum_c\frac1{\sqrt{N_E}}
 \sum_{z,a,u}
 \ket c_{\mathrm{label}}
 \ket z_{\mathrm{rec}}
 \ket0_C
 \ket{z,a,u}_{\mathrm{left}}
 \ket{\psi^{(c)}_{r,a,u}},
 \end{aligned}
\]
where $\ket{\psi^{(c)}_{r,a,u}}$ are unnormalized vectors on registers
$(F,\mathrm{work},\mathrm{adv})$.
Write $R=(r,A,u)$, where $A$ is the first of the low $k$ qubits of $R$.
Define
\[
    \mathrm{left}=(z_E,R).
\]

Here, $\mathsf{CNOT}_{(z_E,r)\to\mathrm{rec}}$ denotes bitwise CNOT gates.

\Needspace{22\baselineskip}
\item Apply the approximate projective implementation of Algorithm~1 given by
Lemma~\ref{lem:api} to registers
\[
 (F,C,\mathrm{left},\mathrm{work},\mathrm{adv}).
\]
More specifically, perform
\begin{equation}\label{eq:inner}
 \begin{aligned}
 &\frac1{\sqrt{|\mathcal C|}}
 \sum_c\frac1{\sqrt{N_E}}
 \sum_{z,a,u}
 \ket c_{\mathrm{label}}
 \ket z_{\mathrm{rec}}
 \ket0_C
 \ket{z,a,u}_{\mathrm{left}}
 \ket{\psi^{(c)}_{r,a,u}}\\[6pt]
 &\xrightarrow{\text{append }\mathrm{aux},\mathrm{est},\mathrm{val}}\\[3pt]
 &\frac1{\sqrt{|\mathcal C|}}
 \sum_c\frac1{\sqrt{N_E}}
 \sum_{z,a,u}
 \ket c_{\mathrm{label}}
 \ket z_{\mathrm{rec}}
 \ket0_C
 \ket{z,a,u}_{\mathrm{left}}
 \ket{\psi^{(c)}_{r,a,u}}\\
 &\qquad\otimes
 \ket0_{\mathrm{aux}}
 \ket0_{\mathrm{est}}
 \ket0_{\mathrm{val}}\\[6pt]
 &\xrightarrow{
 \API_{\beta^{4/3}/16,\,\beta^{2/3}/8}
 [U_{\mathsf{Test}_c}]
 }\\[3pt]
 &\frac1{\sqrt{|\mathcal C|}}
 \sum_{c,z,\widehat p}
 \ket c_{\mathrm{label}}
 \ket z_{\mathrm{rec}}
 \ket{\omega^{(c)}_{z,\widehat p}}
 \ket{\widehat p}_{\mathrm{est}}
 \ket0_{\mathrm{val}}\\[6pt]
 &\xrightarrow{\text{compute }2\widehat p-1}\\[3pt]
 &\frac1{\sqrt{|\mathcal C|}}
 \sum_{c,z,\widehat p}
 \ket c_{\mathrm{label}}
 \ket z_{\mathrm{rec}}
 \ket{\omega^{(c)}_{z,\widehat p}}
 \ket{\widehat p}_{\mathrm{est}}
 \ket{2\widehat p-1}_{\mathrm{val}},
 \end{aligned}
\end{equation}
where $\widehat p=\widehat p_{\mathrm{in}}$ is the estimate returned by the estimator
and $\ket{\omega^{(c)}_{z,\widehat p}}$ are unnormalized vectors on registers
\[
 (F,C,\mathrm{left},\mathrm{work},\mathrm{adv},\mathrm{aux}).
\]

\Needspace{34\baselineskip}
\item For each $\widehat p$, define
\[
 \begin{aligned}
 \widehat\theta&=2\widehat p-1,\\
 g(x)&=\frac{2x}{1+x^2},\\
 p_{\mathrm{acc}}&=
 \frac{1+g(\beta^{-2/3}\widehat\theta)}2,\\
 \tau_{\widehat p}&=\lfloor 2^\ell p_{\mathrm{acc}}\rfloor.
 \end{aligned}
\]
Let $\mathrm{thr}$, $h$, and $t_2$ be fresh registers consisting of $\ell+1$, $\ell$,
and one qubit, respectively.

Perform
\[
 \begin{aligned}
 &\frac1{\sqrt{|\mathcal C|}}
 \sum_{c,z,\widehat p}
 \ket c_{\mathrm{label}}
 \ket z_{\mathrm{rec}}
 \ket{\omega^{(c)}_{z,\widehat p}}
 \ket{\widehat p}_{\mathrm{est}}
 \ket{\widehat\theta}_{\mathrm{val}}\\[6pt]
 &\xrightarrow{\text{append }\mathrm{thr},h,t_2}\\[3pt]
 &\frac1{\sqrt{|\mathcal C|}}
 \sum_{c,z,\widehat p}
 \ket c_{\mathrm{label}}
 \ket z_{\mathrm{rec}}
 \ket{\omega^{(c)}_{z,\widehat p}}
 \ket{\widehat p}_{\mathrm{est}}
 \ket{\widehat\theta}_{\mathrm{val}}\\
 &\qquad\otimes
 \ket0_{\mathrm{thr}}
 \ket{0^\ell}_h
 \ket0_{t_2}\\[6pt]
 &\xrightarrow{\text{compute }\tau_{\widehat p}}\\[3pt]
 &\frac1{\sqrt{|\mathcal C|}}
 \sum_{c,z,\widehat p}
 \ket c_{\mathrm{label}}
 \ket z_{\mathrm{rec}}
 \ket{\omega^{(c)}_{z,\widehat p}}
 \ket{\widehat p,\widehat\theta,\tau_{\widehat p}}_{\mathrm{est},\mathrm{val},\mathrm{thr}}\\
 &\qquad\otimes
 \ket{0^\ell}_h\ket0_{t_2}\\[6pt]
 &\xrightarrow{H_h^{\otimes\ell}}\\[3pt]
 &\frac1{\sqrt{|\mathcal C|}}
 \sum_{c,z,\widehat p}
 \ket c_{\mathrm{label}}
 \ket z_{\mathrm{rec}}
 \ket{\omega^{(c)}_{z,\widehat p}}
 \ket{\widehat p,\widehat\theta,\tau_{\widehat p}}_{\mathrm{est},\mathrm{val},\mathrm{thr}}\\
 &\qquad\otimes
 \frac1{\sqrt{2^\ell}}
 \sum_{h=0}^{2^\ell-1}
 \ket h_h\ket0_{t_2}\\[6pt]
 &\xrightarrow{\text{compare }h<\tau_{\widehat p}}\\[3pt]
 &\frac1{\sqrt{|\mathcal C|}}
 \sum_{c,z,\widehat p}
 \ket c_{\mathrm{label}}
 \ket z_{\mathrm{rec}}
 \ket{\omega^{(c)}_{z,\widehat p}}
 \ket{\widehat p,\widehat\theta,\tau_{\widehat p}}_{\mathrm{est},\mathrm{val},\mathrm{thr}}\\
 &\qquad\otimes
 \frac1{\sqrt{2^\ell}}
 \left(
 \sum_{h=0}^{\tau_{\widehat p}-1}
 \ket h_h\ket1_{t_2}
 +
 \sum_{h=\tau_{\widehat p}}^{2^\ell-1}
 \ket h_h\ket0_{t_2}
 \right).
 \end{aligned}
\]
\end{enumerate}
Designate $t_2$ as the output qubit.

Retain all registers without measurement. Denote the resulting unitary circuit by $U_{\mathsf{Inner}}$.\par
\endgroup

\Needspace{36\baselineskip}
\begingroup
\setlength{\abovedisplayskip}{7pt plus 1pt minus 1pt}
\setlength{\belowdisplayskip}{7pt plus 1pt minus 1pt}
\setlength{\abovedisplayshortskip}{3pt plus 1pt minus 1pt}
\setlength{\belowdisplayshortskip}{4pt plus 1pt minus 1pt}
\pdfbookmark[3]{3. The distinguisher}{outercircuit}
\paragraph{Algorithm 3. $\cA(\rho_b)\to\{0,1\}$.}
Let $\rho_b$ be the input state on register $R$, and let $\kappa_{\cD}$
be the given advice state on register $\mathrm{adv}$.

For the purpose of describing the state transitions, let $\ket{\phi_b}_{ER}$
and $\ket{\kappa}_{\mathrm{adv},\mathrm{ref}}$ be purifications satisfying
\[
 \begin{aligned}
 \tr_E\bigl(\prj{\phi_b}\bigr)&=\rho_b,\\
 \tr_{\mathrm{ref}}\bigl(\prj{\kappa}\bigr)&=\kappa_{\cD}.
 \end{aligned}
\]
All operations act trivially on $E$ and $\mathrm{ref}$.

\begin{enumerate}[wide=0pt,label=\textbf{Step~\arabic*.},ref=\arabic*,itemsep=6pt]
\item Pad $R$ with zeros to dimension $D$, and perform
\[
 \begin{aligned}
 &\ket{\phi_b}_{ER}\ket{\kappa}_{\mathrm{adv},\mathrm{ref}}\\[5pt]
 &\xrightarrow{\text{append }F,\mathrm{work}}
 \ket{\phi_b}_{ER}\ket0_F\ket0_{\mathrm{work}}\ket{\kappa}_{\mathrm{adv},\mathrm{ref}}.
 \end{aligned}
\]

\item Apply the approximate projective implementation of Algorithm~2 given by
Lemma~\ref{lem:api} to registers
\[
 (R,F,\mathrm{work},\mathrm{adv}).
\]
More specifically, perform
\begin{equation}\label{eq:outer}
 \begin{aligned}
 &\ket{\phi_b}_{ER}\ket0_F\ket0_{\mathrm{work}}\ket{\kappa}_{\mathrm{adv},\mathrm{ref}}\\[6pt]
 &\xrightarrow{\text{append }\mathrm{aux}_{\mathrm{out}},\,\mathrm{est}_{\mathrm{out}}}\\[3pt]
 &\ket{\phi_b}_{ER}\ket0_F\ket0_{\mathrm{work}}\ket{\kappa}_{\mathrm{adv},\mathrm{ref}}
 \ket0_{\mathrm{aux}_{\mathrm{out}}}\ket0_{\mathrm{est}_{\mathrm{out}}}\\[6pt]
 &\xrightarrow{\API_{1/(5q),\,\beta^{2/3}}[U_{\mathsf{Inner}}]}\\[3pt]
 &\sum_{\widehat p_{\mathrm{out}}}
 \ket{\omega^{(b)}_{\widehat p_{\mathrm{out}}}}
 \ket{\widehat p_{\mathrm{out}}}_{\mathrm{est}_{\mathrm{out}}},
 \end{aligned}
\end{equation}
where $\ket{\omega^{(b)}_{\widehat p_{\mathrm{out}}}}$ are unnormalized vectors on registers
\[
 (E,R,F,\mathrm{work},\mathrm{adv},\mathrm{ref},\mathrm{aux}_{\mathrm{out}}).
\]
Here, $U_{\mathsf{Inner}}$ includes all four steps of Algorithm~2,
including the preparation of $c$ in $\mathrm{label}$.

\item Measure $\mathrm{est}_{\mathrm{out}}$ in the computational basis and obtain
$\widehat p_{\mathrm{out}}$. More specifically,
\[
 \begin{aligned}
 &\sum_p\ket{\omega^{(b)}_p}\ket p_{\mathrm{est}_{\mathrm{out}}}\\[6pt]
 &\xrightarrow{\text{measure }\mathrm{est}_{\mathrm{out}}}
 \frac{\ket{\omega^{(b)}_{\widehat p_{\mathrm{out}}}}}
      {\op{\omega^{(b)}_{\widehat p_{\mathrm{out}}}}}
 \ket{\widehat p_{\mathrm{out}}}_{\mathrm{est}_{\mathrm{out}}},
 \end{aligned}
\]
with probability
\[
 \Pr[\mathrm{est}_{\mathrm{out}}=\widehat p_{\mathrm{out}}]
 =\op{\omega^{(b)}_{\widehat p_{\mathrm{out}}}}^2.
\]
Output
\[
 \boxed{\cA(\rho_b)=
 \begin{cases}
 0 & \text{if }\widehat p_{\mathrm{out}}\geq 1/2,\\
 1 & \text{otherwise}.
 \end{cases}}
\]
\end{enumerate}
\endgroup

\Needspace{12\baselineskip}
\pdfbookmark[2]{Analysis of the distinguisher}{analysis}
\par\addvspace{\baselineskip}\noindent{\large\bfseries Analysis of $\cA$}\par
\medskip
\noindent
We identify the POVMs of Algorithms~1 and~2 on their full input spaces.

\paragraph{Algorithm 1. The POVM for a fixed label.}
Fix an arbitrary $c=(j,U_E,U_R)$. We show that Algorithm~1 implements the POVM
\[
 \mathcal M^{(c)}=\left(\frac{I-P_cLP_c}{2},\frac{I+P_cLP_c}{2}\right),
\]
where
\begin{equation}\label{eq:P}
 P_c\coloneqq U_{\cD,c}^\dagger\Pi_{\mathrm{out}=0}U_{\cD,c},\qquad
 L\coloneqq\prj1_C\otimes J,\qquad
 J\coloneqq(\prj0-\prj1)_A\otimes I.
\end{equation}
More specifically, for any state $\omega$ on $(F,C,\mathrm{left},\mathrm{work},\mathrm{adv})$, we show that
\begin{equation}\label{eq:test-prob}
 \Pr\!\left[b=1 : b\leftarrow\mathsf{Test}_c(\omega)\right]
 =\tr\!\left(\frac{I+P_cLP_c}{2}\omega\right).
\end{equation}
Here $b\leftarrow\mathsf{Test}_c(\omega)$ means running $U_{\mathsf{Test}_c}$ on $\omega$ with fresh
ancillas initialized to zero and measuring $t_1$ in the computational basis to obtain $b$.
This measurement defines the output distribution. The circuit supplied to $\API$ remains coherent.
We allow arbitrary states of $F$ and $\mathrm{work}$ since these registers need not remain in their
initial states during $\API$.

\begin{proof}
By Steps~1 and~2 of Algorithm~1, an arbitrary input vector $\ket\psi$ undergoes the transformation
\[
 \begin{aligned}
 \ket0_{d'}\ket\psi
 &\longmapsto U_{\cD,c}^\dagger\,\mathsf{CNOT}_{\mathrm{out}\to d'}\,
 U_{\cD,c}\ket0_{d'}\ket\psi\\
 &=\sum_{d=0}^1\ket d_{d'}U_{\cD,c}^\dagger\Pi_{\mathrm{out}=d}U_{\cD,c}\ket\psi\\
 &=\ket0_{d'}P_c\ket\psi+\ket1_{d'}(I-P_c)\ket\psi.
 \end{aligned}
\]
Thus, on input $\omega$, the unnormalized state of the input registers in the $d'=0$ branch is
$P_c\omega P_c$. Step~3 records the computational basis values of $C$ and $A$ in $\gamma$ and $a'$.
By Step~\ref{step:test-output}, measuring $t_1$ yields $1$ with certainty for $(d',\gamma,a')=(0,1,0)$
and $0$ with certainty for $(d',\gamma,a')=(0,1,1)$. For $(d',\gamma)\ne(0,1)$, the outcome is uniform.
Since distinct records are orthogonal, we can sum their contributions to the probability of outcome $1$.
\[
 \begin{aligned}
 &\Pr\!\left[b=1 : b\leftarrow\mathsf{Test}_c(\omega)\right]\\
 &\quad=\underbrace{\tr\!\left((\prj1_C\otimes\prj0_A\otimes I)P_c\omega P_c\right)}
              _{(d',\gamma,a')=(0,1,0)}
 +\underbrace{\frac12\left(1-\tr\!\left((\prj1_C\otimes I)P_c\omega P_c\right)\right)}
              _{(d',\gamma)\ne(0,1)}\\[4pt]
 &\quad=\frac12+\frac12\tr\!\left(
 \bigl(\prj1_C\otimes(\prj0-\prj1)_A\otimes I\bigr)P_c\omega P_c\right)\\
 &\quad=\frac12+\frac12\tr(LP_c\omega P_c)\\
 &\quad=\frac12+\frac12\tr(P_cLP_c\omega)\\
 &\quad=\tr\!\left(\frac{I+P_cLP_c}{2}\omega\right).
 \end{aligned}
\]
The last two equalities use cyclicity of the trace and $\tr(\omega)=1$, respectively.
Since~\eqref{eq:test-prob} holds for every input state $\omega$, the POVM of Algorithm~1 is
\begin{equation}\label{eq:PLP}
 \mathcal M^{(c)}=\left(\frac{I-P_cLP_c}{2},\frac{I+P_cLP_c}{2}\right).
 \qedhere
\end{equation}
\end{proof}

\Needspace{13\baselineskip}
\pdfbookmark[3]{Algorithm 2. The measurement implemented by Inner}{analysis-inner}
\paragraph{Algorithm 2. The POVM of $\mathsf{Inner}$.}
We show that Algorithm~2 implements a binary POVM
\[
 \left(\frac{I-\Qt}{2},\frac{I+\Qt}{2}\right)
 \quad\text{with}\quad
 \op{\Qt-Q}\le\beta^{2/3}.
\]
Here $Q$ is obtained by applying $g$ to the rescaled observable of Algorithm~1
for each record $z$ in Step~2 and averaging over the label $c$.
More specifically, for every state $\varrho$ on $(R,F,\mathrm{work},\mathrm{adv})$,
\begin{equation}\label{eq:inner-prob}
 \Pr\!\left[b=1 : b\leftarrow\mathsf{Inner}(\varrho)\right]
 =\tr\!\left(\frac{I+\Qt}{2}\varrho\right),
 \qquad
 \left|\tr\bigl((\Qt-Q)\varrho\bigr)\right|\le\beta^{2/3}.
\end{equation}
For each label $c=(j,U_E,U_R)$ and record $z=(z_E,r)$ in Step~2, define
\begin{equation}\label{eq:A}
 R_r=(\bra r\otimes I_y)U_R,\qquad
 A_{c,z}=\frac1{\sqrt{N_E}}\,
 \iota_j\bigl(\ket0_C\otimes\ket z\otimes R_r\bigr).
\end{equation}
As in~\eqref{eq:sigma}, the isometry $\iota_j$ leaves $C$ unchanged and pads each field of
$\mathrm{left}$ with leading zeros to its maximum width over $j$. The ideal observable is
\begin{equation}\label{eq:Q}
 Q=\E_{c\leftarrow\mathcal C}\sum_z
 A_{c,z}^\dagger\,g(\beta^{-2/3}P_cLP_c)\,A_{c,z},
 \qquad g(t)=\frac{2t}{1+t^2}.
\end{equation}
In~\eqref{eq:inner-prob}, $b\leftarrow\mathsf{Inner}(\varrho)$ means running
$U_{\mathsf{Inner}}$ with fresh qubits initialized to zero and measuring $t_2$.
We use the fixed-length implementation of Step~1, including its trial records.
The ideal observable $Q$ uses the exactly uniform label displayed in Step~1.
Algorithm~3 uses the entire fixed-length circuit coherently.

\begin{proof}
\emph{Step~2. The input to Algorithm~1 for a fixed record.}
For a fixed label $c$, group the terms in Step~2 by the record $z$ and use~\eqref{eq:A} to obtain
\[
 \begin{aligned}
 \ket\psi
 &\longmapsto
 \frac1{\sqrt{N_E}}\sum_{z_E,r}\ket{z_E,r}_{\mathrm{rec}}\,
 \iota_j\bigl(\ket0_C\ket{z_E,r}\otimes R_r\ket\psi\bigr)\\
 &=\sum_z\ket z_{\mathrm{rec}}\otimes A_{c,z}\ket\psi .
 \end{aligned}
\]
Here $A_{c,z}$ acts as the identity on $F,\mathrm{work},\mathrm{adv}$ and any reference.
For input $\varrho$, the probability of record $z$ and the corresponding
conditional state (when this probability is positive) are
\begin{equation}\label{eq:branch}
 \begin{aligned}
 \Pr\!\left[z'=z :
 \begin{array}{l}
 \text{run Step~2 on $\varrho$ with label $c$},\\
 \text{measure $\mathrm{rec}$ to obtain $z'$}
 \end{array}\right]
 &=\tr(A_{c,z}\varrho A_{c,z}^\dagger),\\
 \varrho_{c,z}&=\frac{A_{c,z}\varrho A_{c,z}^\dagger}{\tr(A_{c,z}\varrho A_{c,z}^\dagger)} .
 \end{aligned}
\end{equation}
Indeed, $\iota_j^\dagger\iota_j=I$ and the sum over $z_E$ has $N_E$ terms, so
\begin{equation}\label{eq:branches}
 \sum_z A_{c,z}^\dagger A_{c,z}
 =\frac1{N_E}\sum_{z_E,r}R_r^\dagger R_r
 =U_R^\dagger\Bigl(\sum_r\prj r\otimes I_y\Bigr)U_R=I .
\end{equation}

\medskip\noindent
\emph{Steps~3 and~4. The output distribution for a fixed record.}
The registers $\mathrm{label}$, $\mathrm{rec}$ and $\mathrm{est}$ keep distinct
values orthogonal. For the distribution of $t_2$ we may therefore read each
record as soon as it is written. For fixed $c,z$, write $p_{c,z}^{(1)}$ for
the probability that $t_2$ is $1$ on input $\varrho_{c,z}$. Steps~3 and~4 give
\begin{equation}\label{eq:inner-experiment}
 p_{c,z}^{(1)}=\Pr\!\left[
 h<\lfloor2^\ell p_{\mathrm{acc}}\rfloor :
 \begin{array}{l}
 \widehat p_{\mathrm{in}}\leftarrow
 \API_{\beta^{4/3}/16,\,\beta^{2/3}/8}[U_{\mathsf{Test}_c}](\varrho_{c,z})\\
 \widehat\theta=2\widehat p_{\mathrm{in}}-1\\
 p_{\mathrm{acc}}=(1+g(\beta^{-2/3}\widehat\theta))/2\\
 h\leftarrow\{0,\ldots,2^\ell-1\}
 \end{array}
 \right].
\end{equation}
For each pair $(c,z)$ of positive probability, the output bit $b$ satisfies
\[
 \E[2b-1\mid\mathrm{label}=c,\mathrm{rec}=z]=2p_{c,z}^{(1)}-1.
\]
For a fixed estimate $\widehat p_{\mathrm{in}}$, exactly
$\lfloor 2^\ell p_{\mathrm{acc}}\rfloor$ values of the independent
uniform integer $h$ pass the comparison. Hence
\begin{equation}\label{eq:est}
 \begin{aligned}
 &\Pr\!\left[h<\lfloor 2^\ell p_{\mathrm{acc}}\rfloor :
 h\leftarrow\{0,\ldots,2^\ell-1\}\right]
 =2^{-\ell}\lfloor 2^\ell p_{\mathrm{acc}}\rfloor,\\
 &\left|2\cdot2^{-\ell}\lfloor 2^\ell p_{\mathrm{acc}}\rfloor-1
       -g(\beta^{-2/3}\widehat\theta)\right|
 =2\left|2^{-\ell}\lfloor 2^\ell p_{\mathrm{acc}}\rfloor-p_{\mathrm{acc}}\right|
 <2^{1-\ell}.
 \end{aligned}
\end{equation}

Next consider the estimate. Write $P_cLP_c=\sum_\theta\theta\Pi_\theta^{(c)}$.
By~\eqref{eq:PLP} the probability operator for outcome $1$ is
$\sum_\theta(1+\theta)\Pi_\theta^{(c)}/2$. Thus an exact projective implementation gives
\[
 \Pr\!\left[2p_\star-1=\theta :
 p_\star\leftarrow\PI(\mathcal M^{(c)})(\varrho_{c,z})\right]
 =\tr(\Pi_\theta^{(c)}\varrho_{c,z}).
\]
With an exact projective implementation and no rounding, the corresponding
conditional expectation is
\begin{equation}\label{eq:branch-mean}
 \begin{aligned}
 &\E\!\left[g(\beta^{-2/3}(2p_\star-1)) :
 p_\star\leftarrow\PI(\mathcal M^{(c)})(\varrho_{c,z})\right]\\
 &\quad=\sum_\theta g(\beta^{-2/3}\theta)\tr(\Pi_\theta^{(c)}\varrho_{c,z})
 =\tr\!\left(g(\beta^{-2/3}P_cLP_c)\varrho_{c,z}\right).
 \end{aligned}
\end{equation}

To compare with~\eqref{eq:inner-experiment}, we use the joint law in
Lemma~\ref{lem:api}. In probability expressions below,
$(p_\star,\widehat p)\leftarrow\API_{\eta,\delta}[U](\omega)$ means that
$p_\star$ has law~\eqref{eq:api-law} and $\widehat p$ has the conditional
law of the estimator given $p_\star$. The circuit returns only $\widehat p$.
Since $\widehat\theta-(2p_\star-1)=2(\widehat p_{\mathrm{in}}-p_\star)$,
\eqref{eq:api-tail} gives
\begin{equation}\label{eq:inner-tail}
 \Pr\!\left[
 \left|\widehat\theta-(2p_\star-1)\right|\ge\frac{\beta^{4/3}}8 :
 \begin{array}{l}
 (p_\star,\widehat p_{\mathrm{in}})\leftarrow
 \API_{\beta^{4/3}/16,\,\beta^{2/3}/8}[U_{\mathsf{Test}_c}](\varrho_{c,z})\\
 \widehat\theta=2\widehat p_{\mathrm{in}}-1
 \end{array}\right]\le\frac{\beta^{2/3}}8 .
\end{equation}
On the complementary event use $|g'(t)|=2|1-t^2|/(1+t^2)^2\le2$.
On the event in~\eqref{eq:inner-tail} use $|g|\le1$. Under the same joint law,
\begin{equation}\label{eq:g-inner}
 \begin{aligned}
 &\E\!\left[
 \bigl|g(\beta^{-2/3}\widehat\theta)-g(\beta^{-2/3}(2p_\star-1))\bigr| :
 \begin{array}{l}
 (p_\star,\widehat p_{\mathrm{in}})\leftarrow
 \API_{\beta^{4/3}/16,\,\beta^{2/3}/8}[U_{\mathsf{Test}_c}](\varrho_{c,z})\\
 \widehat\theta=2\widehat p_{\mathrm{in}}-1
 \end{array}\right]\\
 &\quad\le 2\beta^{-2/3}\frac{\beta^{4/3}}8+
           2\frac{\beta^{2/3}}8=\tfrac12\beta^{2/3}.
 \end{aligned}
\end{equation}
To compare $2p_{c,z}^{(1)}-1$ with~\eqref{eq:branch-mean}, first average
over $h$ in~\eqref{eq:inner-experiment}. Then add and subtract
$g(\beta^{-2/3}\widehat\theta)$ inside the expectation over the same joint
law as in~\eqref{eq:g-inner}. The rounding and estimation errors are bounded
by~\eqref{eq:est} and~\eqref{eq:g-inner}, respectively. This gives
\begin{equation}\label{eq:branch-bound}
 \begin{aligned}
 &\left|2p_{c,z}^{(1)}-1-\tr\bigl(g(\beta^{-2/3}P_cLP_c)\varrho_{c,z}\bigr)\right|\\
 &\quad=\left|\E\!\left[2^{1-\ell}\lfloor 2^\ell p_{\mathrm{acc}}\rfloor-1
              -g(\beta^{-2/3}(2p_\star-1))\right]\right|\\
 &\quad\le\E\!\left[\left|2^{1-\ell}\lfloor 2^\ell p_{\mathrm{acc}}\rfloor-1
              -g(\beta^{-2/3}\widehat\theta)\right|\right]
      +\E\!\left[\left|g(\beta^{-2/3}\widehat\theta)
              -g(\beta^{-2/3}(2p_\star-1))\right|\right]\\
 &\quad\le 2^{1-\ell}+\tfrac12\beta^{2/3}.
 \end{aligned}
\end{equation}

\medskip\noindent
\emph{Averaging over the records and the label.}
To compute the distribution of $b$, we may read the label after
Step~1 and the record after Step~2. By~\eqref{eq:branch} and~\eqref{eq:inner-experiment},
\begin{equation}\label{eq:inner-average}
 \begin{aligned}
 &\Pr[b=1:b\leftarrow\mathsf{Inner}(\varrho)]\\
 &\quad=\sum_c\Pr\!\left[c'=c :
 \begin{array}{l}
 \text{run Step~1 on $\varrho$},\\
 \text{measure $\mathrm{label}$ to obtain $c'$}
 \end{array}\right]
 \sum_z\tr(A_{c,z}\varrho A_{c,z}^\dagger)\,p_{c,z}^{(1)} .
 \end{aligned}
\end{equation}
The sum over $z$ is restricted to records satisfying
$\tr(A_{c,z}\varrho A_{c,z}^\dagger)>0$. Consider first the uniform label
in~\eqref{eq:Q}. When we average~\eqref{eq:branch-mean} over $z$, the
probability of record $z$ given $c$ cancels the denominator of
$\varrho_{c,z}$ in~\eqref{eq:branch}. Thus
\begin{equation}\label{eq:ideal-mean}
 \begin{aligned}
 &\E_{c\leftarrow\mathcal C}\sum_z
 \tr(A_{c,z}\varrho A_{c,z}^\dagger)
 \tr\!\left(g(\beta^{-2/3}P_cLP_c)\varrho_{c,z}\right)\\
 &\quad=\E_{c\leftarrow\mathcal C}\sum_z
 \tr\!\left(g(\beta^{-2/3}P_cLP_c)A_{c,z}\varrho A_{c,z}^\dagger\right)\\
 &\quad=\tr\!\left(\left(\E_{c\leftarrow\mathcal C}\sum_z
 A_{c,z}^\dagger g(\beta^{-2/3}P_cLP_c) A_{c,z}\right)\varrho\right)
 =\tr(Q\varrho).
 \end{aligned}
\end{equation}
Since the probabilities of the records sum to one by~\eqref{eq:branches}, weighting
the errors in~\eqref{eq:branch-bound} in the same way gives
\[
 \left|\E_{c\leftarrow\mathcal C}\sum_z
 \tr(A_{c,z}\varrho A_{c,z}^\dagger)(2p_{c,z}^{(1)}-1)-\tr(Q\varrho)\right|
 \le 2^{1-\ell}+\tfrac12\beta^{2/3}.
\]

Finally, account for the label distribution in~\eqref{eq:inner-average}.
As in $\Gen$, use $\log_2 q$ Hadamards for $j-1$ and select the first
success among $\ell$ independent coherent trials for each Clifford index,
retaining the trial records and using the identity if all trials fail.
Conditioned on success for both indices, the label is uniform. For
$G=|\mathrm{Cliff}(D)|$ the probability of a fallback on either index is at
most $2(1-G/2^{\lceil\log_2G\rceil})^\ell\le2^{1-\ell}$. The histories are
orthogonal and $2b-1\in[-1,1]$, so the change in its mean is at most
$2\cdot2^{1-\ell}$. Writing $(I+\Qt)/2$ for the actual POVM
element for outcome $1$, we obtain
\begin{equation}\label{eq:api-inner-norm}
 \begin{aligned}
 \left|\tr((\Qt-Q)\varrho)\right|
 &=\left|2\Pr[b=1:b\leftarrow\mathsf{Inner}(\varrho)]-1-\tr(Q\varrho)\right|\\
 &\le\tfrac12\beta^{2/3}+2^{1-\ell}+2^{2-\ell}
 \le\beta^{2/3},
 \end{aligned}
\end{equation}
where $2^{-\ell}=2^{-\lambda}q^{-4}/16$ and $\beta^{2/3}=q^{-4}$.
Taking the supremum over pure inputs gives $\op{\Qt-Q}\le\beta^{2/3}$
since $\Qt-Q$ is Hermitian.
\end{proof}

\Needspace{14\baselineskip}
\pdfbookmark[3]{Algorithm 3. The sign decision}{analysis-outer}
\paragraph{Algorithm 3. The sign of an eigenvalue of $\Qt$.}
We show that Algorithm~3 guesses $0$ exactly when its estimate
$2\widehat p_{\rm out}-1$ of an eigenvalue $x_\star$ of $\Qt$ is nonnegative.
The eigenvalue has the spectral distribution of $\Qt$ on the initialized
input. The estimate differs from $x_\star$ by less than $2/(5q)$ except
with probability at most $\beta^{2/3}$.

More specifically, let $\rho$ be any input state on $R$, padded to dimension $D$.
Using the purification of the advice in Algorithm~3, write
\[
 V\ket\psi=\ket\psi\ket0_F\ket0_{\mathrm{work}}\ket\kappa_{\mathrm{adv},\mathrm{ref}},
 \qquad \Qt=\sum_x x\Pi_x .
\]
We extend all operators by the identity on $\mathrm{ref}$. Then
\begin{equation}\label{eq:outer-prob}
 \Pr[a=0:a\leftarrow\cA(\rho)]
 =\Pr\!\left[2\widehat p_{\mathrm{out}}-1\ge0 :
 \widehat p_{\mathrm{out}}\leftarrow
 \API_{1/(5q),\,\beta^{2/3}}[U_{\mathsf{Inner}}](V\rho V^\dagger)\right].
\end{equation}
For the joint law of this call, set $x_\star=2p_\star-1$. We have
\begin{equation}\label{eq:impl}
 \begin{aligned}
 \Pr\!\left[x_\star=x :
 \begin{array}{l}
 (p_\star,\widehat p_{\mathrm{out}})\leftarrow
 \API_{1/(5q),\,\beta^{2/3}}[U_{\mathsf{Inner}}](V\rho V^\dagger)\\
 x_\star=2p_\star-1
 \end{array}\right]
 &=\tr(\Pi_x V\rho V^\dagger),\\[3pt]
 \Pr\!\left[\left|2\widehat p_{\mathrm{out}}-1-x_\star\right|\ge\tfrac{2}{5q} :
 \begin{array}{l}
 (p_\star,\widehat p_{\mathrm{out}})\leftarrow
 \API_{1/(5q),\,\beta^{2/3}}[U_{\mathsf{Inner}}](V\rho V^\dagger)\\
 x_\star=2p_\star-1
 \end{array}\right]
 &\le\beta^{2/3}.
 \end{aligned}
\end{equation}

\begin{proof}
Step~1 prepares $V\rho V^\dagger$, with $\mathrm{ref}$ left untouched.
Step~2 calls the estimator on all four steps of Algorithm~2, including
the preparation of the label. Step~3 outputs $0$ if and only if
$\widehat p_{\mathrm{out}}\ge1/2$, giving~\eqref{eq:outer-prob}.
By~\eqref{eq:inner-prob}, the operator whose eigenvalue is estimated is
\[
 \frac{I+\Qt}{2}=\sum_x\frac{1+x}{2}\Pi_x .
\]
Thus $p_\star=(1+x)/2$ has probability $\tr(\Pi_x V\rho V^\dagger)$
by~\eqref{eq:api-law}. This gives the first line of~\eqref{eq:impl}.
For the second, condition on $x_\star=x$. By~\eqref{eq:api-tail},
\[
 \Pr\!\left[\left|2\widehat p_{\mathrm{out}}-1-x\right|\ge\tfrac{2}{5q}
              \mid x_\star=x\right]
 =\Pr\!\left[\left|\widehat p_{\mathrm{out}}-p_\star\right|\ge\tfrac1{5q}
              \mid p_\star=\tfrac{1+x}{2}\right]\le\beta^{2/3}.
\]
Only $x$ with positive probability enter this conditional calculation.
Weighting by the first line of~\eqref{eq:impl} gives
\[
 \sum_{x:\,\tr(\Pi_xV\rho V^\dagger)>0}
 \tr(\Pi_xV\rho V^\dagger)\,
 \Pr\!\left[\left|2\widehat p_{\rm out}-1-x\right|\ge\tfrac2{5q}
             \mid x_\star=x\right]
 \le\beta^{2/3}\sum_x\tr(\Pi_x V\rho V^\dagger)=\beta^{2/3}.
\]
The variable $x_\star$ describes the mixture in Lemma~\ref{lem:api}.
Algorithm~3 only reads $\widehat p_{\mathrm{out}}$.
\end{proof}

\paragraph{Efficiency and advice.}
The two Clifford indices can be decoded reversibly. The label controls the
resulting gates and the wire permutations specified by $j$, with unused
positions acting as identities. All trial records are retained. Since
$\beta^{-2/3}=q^4$ and the estimate is rational, reversible integer arithmetic
computes $\lfloor 2^\ell p_{\mathrm{acc}}\rfloor$ exactly in polynomial time.
Lemma~\ref{lem:api} gives a polynomial-size circuit and its inverse first for
the inner call and then for the outer call. Both calls include
$F,\mathrm{work},\mathrm{adv}$ in the input. They leave the advice out of
the zero test on fresh qubits and never prepare it again. Thus $\cA$ uses one copy each of the challenge and the
given advice and runs in quantum polynomial time.

\Needspace{13\baselineskip}
\pdfbookmark[2]{From eigenvalue estimates to distinguishing advantage}{twoclaims}
\paragraph{From eigenvalue estimates to distinguishing advantage.}
Algorithm~3 estimates an eigenvalue of $\Qt$. To distinguish $\rho_0$ from
$\rho_1$, we want the sign of an eigenvalue of $X$. Write
\begin{equation}\label{eq:scale-function}
 X=\sum_{i=1}^D s_i\prj{v_i},\qquad f(s)=\frac1q\sum_{j=1}^q g(2^j s).
\end{equation}
For $2^{-q}\le |s_i|\le1/2$, take $j=\lceil\log_2(1/|s_i|)\rceil\in[q]$.
Then $1\le2^j|s_i|\le2$, and $\min_{1\le t\le2}g(t)=4/5$.
Since $g$ is odd and positive on positive inputs, all summands in
$f(s_i)$ have the sign of $s_i$. Thus
\begin{equation}\label{eq:margin}
 \frac{s_i}{|s_i|} f(s_i)=\frac1q\sum_{j'=1}^q g(2^{j'}|s_i|)
 \ge\frac{g(2^j|s_i|)}q\ge\frac4{5q}.
\end{equation}
For such an $i$, suppose first that $\Qt V\vv=f(s_i)V\vv$. Then
$x_\star=f(s_i)$ with certainty on input $\vv$. By~\eqref{eq:impl}
and~\eqref{eq:margin}, Algorithm~3 would recover the sign of $s_i$
with probability at least $1-\beta^{2/3}$.

In general, $V\vv$ can have components in several eigenspaces of $\Qt$.
The first claim bounds the loss in advantage by three terms, accounting for
$|s_i|<2^{-q}$, the error of the outer estimator, and the weighted squared
error in the eigenvector equation, respectively. The second claim bounds
the same weighted sum using the hypothesis on $\cD$.

\begin{claim}[{\hyperref[sec:loss]{From approximate eigenvectors to distinguishing advantage}}]\label{cl:loss}
For the distinguisher $\cA$ of Algorithm~3,
\begin{equation}\label{eq:loss}
 d-\Adv_{\cA}(\rho_0,\rho_1)
 \le 2^{n+1-q}+2d\beta^{2/3}
 +2\left(\frac{5q}{2}\right)^2\sum_i |s_i|\,\op{(\Qt-f(s_i)I)V\vv}^2 .
\end{equation}
\end{claim}

\begin{claim}[{\hyperref[sec:approx]{Approximate eigenvectors of $\Qt$}}]\label{cl:approx}
If $\Pr[a=0:a\leftarrow\cD(\sigma_0)]-\Pr[a=0:a\leftarrow\cD(\sigma_1)]\ge1-\epsilon$ as in~\eqref{eq:D}, then
\begin{equation}\label{eq:f}
 \sum_i |s_i|\,\op{(\Qt-f(s_i)I)V\vv}^2\le218\beta^{2/3}.
\end{equation}
\end{claim}

\Needspace{9\baselineskip}
\pdfbookmark[2]{Combining the claims}{combining}
\paragraph{Combining the claims.}
On every length satisfying~\eqref{eq:D}, substitute~\eqref{eq:f}
into~\eqref{eq:loss}. Using $\beta^{2/3}=q^{-4}$ and $d\le1$, we obtain
\begin{align*}
 d-\Adv_{\cA}(\rho_0,\rho_1)
 &\le 2^{n+1-q}+2d\beta^{2/3}+2(5q/2)^2\cdot218\beta^{2/3}\\
 &\le 2^{n+1-q}+2q^{-4}+2725q^{-2}
 \le 2^{n+1-q}+2727q^{-2}.
\end{align*}
The inequalities $q\ge n+\lambda$ and $q\ge1/\Delta$ give~\eqref{eq:target} because
\[
 \frac{d-\Adv_{\cA}(\rho_0,\rho_1)}{\Delta}
 \le \frac{2^{1-\lambda}}{\Delta}+\frac{2727}{q}=o(1).
\]
Thus $\Adv_{\cA}(\rho_0,\rho_1)>d-\Delta$ infinitely often, contradicting~\eqref{eq:weak}.
This proves~\eqref{eq:security}. By~\eqref{eq:actual} and~\eqref{eq:flag},
\[
 \TD(\st_0,\st_1)=1,\qquad
 \Adv_{\cD}(\st_0,\st_1)
 \le (1-\delta_{\rm gen})(1-\epsilon)+\delta_{\rm gen}
 \le1-\frac{\epsilon}{2}=1-\frac1{2q^{24}} .
\]
Choose an integer-valued polynomial $p$ with $p(\lambda)\ge2q^{24}$ in~\eqref{eq:goal}.
\end{proof}

\Needspace{7\baselineskip}
\begin{corollary}\label{cor:efi}
If weak EFI pairs exist, then EFI pairs exist.
\end{corollary}
\begin{proof}
Apply the XOR construction preceding Theorem~\ref{thm:amp} to its output pair.
\end{proof}

\subsection{Proof of Claim \ref*{cl:loss}. Loss in distinguishing advantage}\label{sec:loss}

\begin{proof}
We first express the loss in advantage in terms of the probability of a wrong
sign on each eigenvector of $X$. We then use~\eqref{eq:impl} to bound these
probabilities. On inputs already padded to dimension $D$, Algorithm~3 skips
the padding step. Define
\begin{equation}\label{eq:pi}
 p_i=
 \begin{cases}
 \Pr[a=1:a\leftarrow\cA(\prj{v_i})] & s_i>0,\\
 \Pr[a=0:a\leftarrow\cA(\prj{v_i})] & s_i<0,\\
 0 & s_i=0 .
 \end{cases}
\end{equation}
The kernel has weight zero in the difference of acceptance probabilities.
Since $\tr X=0$, we have $2\sum_{s_i>0}s_i=\sum_i|s_i|=d$.
By linearity of the probability of output $0$ in the input state,
\begin{equation}\label{eq:weighted}
 \begin{aligned}
 &\Pr[a=0:a\leftarrow\cA(\rho_0)]-\Pr[a=0:a\leftarrow\cA(\rho_1)]\\
 &\quad=2\sum_i s_i\Pr[a=0:a\leftarrow\cA(\prj{v_i})]\\
 &\quad=2\sum_{s_i>0}s_i(1-p_i)+2\sum_{s_i<0}s_i p_i
 =d-2\sum_i |s_i|p_i .
 \end{aligned}
\end{equation}
Taking the absolute value can only increase this difference. Thus
\[
 d-\Adv_{\cA}(\rho_0,\rho_1)
 \le 2\sum_{|s_i|<2^{-q}}|s_i|p_i+2\sum_{|s_i|\ge2^{-q}}|s_i|p_i .
\]
For the first sum, use $p_i\le1$. Zero padding preserves rank, so
\[
 \sum_{|s_i|<2^{-q}}|s_i|p_i\le 2^{-q}\operatorname{rank}(X)\le 2^{n-q}.
\]

For the second sum, fix $i$ with $|s_i|\ge2^{-q}$. Since $-I\le2X\le I$,
we can apply~\eqref{eq:margin}. Algorithm~3 compares $2\widehat p_{\rm out}-1$
with zero. On a wrong guess, this quantity is zero or has sign opposite to
$f(s_i)$. Consequently,
\[
 \frac4{5q}\le |f(s_i)|\le|2\widehat p_{\rm out}-1-f(s_i)|
 \le |2\widehat p_{\rm out}-1-x_\star|+|x_\star-f(s_i)|.
\]
At least one of the two errors must be at least $2/(5q)$. By the joint law
in~\eqref{eq:impl}, the first event has probability at most $\beta^{2/3}$.
For the second event we sum the spectral weights on $V\vv$. Explicitly,
\begin{align*}
 p_i
 &\le\Pr\!\left[|2\widehat p_{\rm out}-1-x_\star|\ge\tfrac2{5q} :
 \begin{array}{l}
 (p_\star,\widehat p_{\rm out})\leftarrow
 \API_{1/(5q),\,\beta^{2/3}}[U_{\mathsf{Inner}}](V\prj{v_i}V^\dagger)\\
 x_\star=2p_\star-1
 \end{array}\right]\\
 &\quad+\Pr\!\left[|x_\star-f(s_i)|\ge\tfrac2{5q} :
 \begin{array}{l}
 (p_\star,\widehat p_{\rm out})\leftarrow
 \API_{1/(5q),\,\beta^{2/3}}[U_{\mathsf{Inner}}](V\prj{v_i}V^\dagger)\\
 x_\star=2p_\star-1
 \end{array}\right]\\
 &\le\beta^{2/3}+\sum_{|x-f(s_i)|\ge 2/(5q)}\op{\Pi_x V\vv}^2 .
\end{align*}
Each term in the last sum has $(5q/2)^2(x-f(s_i))^2\ge1$.
Using orthogonality of the $\Pi_x$ gives
\begin{equation}\label{eq:sign}
 \begin{aligned}
 p_i &\le\beta^{2/3}+(5q/2)^2\sum_x (x-f(s_i))^2\op{\Pi_x V\vv}^2\\
     &=\beta^{2/3}+(5q/2)^2\op{(\Qt-f(s_i)I)V\vv}^2.
 \end{aligned}
\end{equation}
Multiply by $|s_i|$, sum over $|s_i|\ge2^{-q}$, and extend the nonnegative
upper bound to all $i$. Adding the small-eigenvalue contribution, we obtain
\begin{align*}
 d-\Adv_{\cA}(\rho_0,\rho_1)
 &\le 2^{n+1-q}+2\sum_i |s_i|\left(\beta^{2/3}
       +(5q/2)^2\op{(\Qt-f(s_i)I)V\vv}^2\right)\\
 &=2^{n+1-q}+2d\beta^{2/3}
     +2(5q/2)^2\sum_i |s_i|\op{(\Qt-f(s_i)I)V\vv}^2 .\qedhere
\end{align*}
\end{proof}

\subsection{Proof of Claim \ref*{cl:approx}. Approximate eigenvectors}\label{sec:approx}

\begin{proof}
We must bound the last sum in~\eqref{eq:loss}. To carry the weights $|s_i|$
through the calculation, set $Z=\sqrt{|X|}$. Since $Z\vv=\sqrt{|s_i|}\vv$
and $f(X)\vv=f(s_i)\vv$, we have
\begin{equation}\label{eq:weighted-norm}
 \sum_i |s_i|\op{(\Qt-f(s_i)I)V\vv}^2
 =\sum_i\op{(\Qt V-Vf(X))Z\vv}^2
 =\ff{(\Qt V-Vf(X))Z}.
\end{equation}
Split the difference into the error of the circuit and the error of its ideal measurement,
\[
 (\Qt V-Vf(X))Z=(\Qt-Q)VZ+(QV-Vf(X))Z .
\]
The analysis of Algorithm~2 already bounds the first term. By~\eqref{eq:api-inner-norm},
\[
 \ff{(\Qt-Q)VZ}\le\op{\Qt-Q}^2\ff{VZ}\le\beta^{4/3}\tr|X|=\beta^{4/3}d .
\]
It remains to prove $\ff{(QV-Vf(X))Z}\le108\beta^{2/3}$.

\paragraph{The comparison for a fixed label and record.}
Throughout this proof $\Ec$ denotes the uniform average in~\eqref{eq:Q}.
Since $j$ is uniform and $\sum_z A_{c,z}^\dagger A_{c,z}=I$ by~\eqref{eq:branches},
\[
 Vf(X)Z=\Ec Vg(2^jX)Z=\Ec\sum_z A_{c,z}^\dagger A_{c,z}Vg(2^jX)Z .
\]
Subtract this expression from $QVZ$ using~\eqref{eq:Q}. We obtain
\begin{equation}\label{eq:comparison}
 (QV-Vf(X))Z=\Ec\sum_z A_{c,z}^\dagger
 \Bigl(g(\beta^{-2/3}P_cLP_c)A_{c,z}VZ-A_{c,z}Vg(2^jX)Z\Bigr).
\end{equation}
The first term in parentheses applies the function after compression. The
second applies it to $X$ before compression. Since $A_{c,z}$ sets $C$ to
zero, its adjoint discards the $C=1$ component of this difference. We will
compare the $C=0$ components using the two matrices $\YY_{0,c},\YY_{1,c}$
whose columns generate the states seen by $\cD$ in~\eqref{eq:Y}.

As in Algorithm~3, $V$ appends the zero registers and the purified advice to
the indicated data registers. Put $V_j=V\iota_j$, where $\iota_j$ pads
$\mathrm{left}$ as in~\eqref{eq:sigma} and preserves $C$ when present.
These maps act columnwise. With the input of $V$ in the subscript, we have
\[
 (A_{c,z}\otimes I_{F,\mathrm{work},\mathrm{adv},\mathrm{ref}})V_R
 =V_{C,\mathrm{left}}A_{c,z},\qquad LV_j=V_j L .
\]
We use $J$ on any register containing $A$,
including $AE$ before compression. The projection $P_c$ may mix different
records in $\mathrm{left}$ and need not preserve the padding.

\Needspace{10\baselineskip}
\pdfbookmark[3]{How the states encode X}{encoding}
\paragraph{How the states encode $X$.}
The coefficient matrix $M$ of $\ket\mu$ connects $\MM_c$ in~\eqref{eq:Y} to $X$ in~\eqref{eq:scale-function}.
We first show that $M^\dagger JM=X$ for the observable $J$ used in~\eqref{eq:P}.
By~\eqref{eq:mu},
\[
 \ket{\phi_a}=\sum_{e,t}\alpha_{a,e,t}\ket{e,t}
 \quad\Longrightarrow\quad
 M_{(a,e),t}=\overline{\alpha_{a,e,t}}/\sqrt2 .
\]
Since $J$ acts by $(-1)^a$ on $\ket a_A$ and
$(\rho_a)_{t,t'}=\sum_e\alpha_{a,e,t}\overline{\alpha_{a,e,t'}}$, we obtain
\begin{equation}\label{eq:M}
 \begin{aligned}
 (M^\dagger JM)_{t,t'}&=\tfrac12\sum_{a,e}(-1)^a
 \alpha_{a,e,t}\overline{\alpha_{a,e,t'}}=X_{t,t'},\\
 (M^\dagger M)_{t,t'}&=\tfrac12\sum_{a,e}
 \alpha_{a,e,t}\overline{\alpha_{a,e,t'}}=\tfrac12(\rho_0+\rho_1)_{t,t'} .
 \end{aligned}
\end{equation}
In particular, $\ff M=\tr(M^\dagger M)=1$.

Fix $c=(j,U_E,U_R)$ and $z=(z_E,r)$ to compute a block of $\MM_c$.
The operator $R_r$ in~\eqref{eq:A} selects the rows of $U_R$ indexed by $r$.
Selecting the rows of $I_A\otimes U_E$ indexed by $z_E$ gives
\begin{equation}\label{eq:rows}
 \Ez=I_A\otimes\bigl((\bra{z_E}\otimes I_{y/2})U_E\bigr).
\end{equation}
By~\eqref{eq:mu}, the coefficient of $\ket{z,a,u}_{\rm left}\ket{z,x}_{R'}$ in~\eqref{eq:zeta} is
\[
 \xi^{(c)}_{z,a,u,x}=\sum_{e,t}(U_E)_{(z_E,u),e}\,M_{(a,e),t}\,
        \overline{(U_R)_{(r,x),t}}=(\Ez M R_r^\dagger)_{(a,u),x}.
\]
The same record $z$ appears on both sides of $\ket{\zeta_c}$, so
\begin{equation}\label{eq:Mtilde}
 M_{\zeta_c}=\sum_z\prj z\otimes \Ez M R_r^\dagger,\qquad
 \MM_c=\sqrt N M_{\zeta_c},\qquad \ff{\MM_c}=N\ff{M_{\zeta_c}}=N .
\end{equation}
Thus the normalization in~\eqref{eq:Y} gives
$\ff{Y_{b,c}}=(Ny+\beta^2 y\ff{\MM_c})/(Ny(1+\beta^2))=1$ for each $c$.

\paragraph{Block-diagonal matrices indexed by $z$.}
Here $\ket z$ indexes the $N$ unpadded blocks. Define the two maps
\begin{equation}\label{eq:lifts}
 \RR(B)=\frac1{\sqrt{N_E}}\sum_z\prj z\otimes R_rB,\qquad
 \EE(B)=\frac1{\sqrt{N_R}}\sum_z\prj z\otimes\Ez B .
\end{equation}
For $B$ with $D$ or $2D$ rows, respectively, and $m$ columns, each output has
$Ny$ rows and $Nm$ columns. For a $D\times D$
matrix $B$, the $z$ block of columns of $V_j\bb{\RR(B)}0$ contains the
branch of $VB$ indexed by $z$. Indeed,
\begin{equation}\label{eq:columns}
 V_j\bb{\RR(B)}0(\ket z\otimes I_D)=A_{c,z} VB,\qquad [B']_0=(\bra0_C\otimes I)B'.
\end{equation}
The notation $[B']_0$ selects the rows with $C=0$ and imposes no restriction
on any other register, including the padding qubits.

\paragraph{Writing the difference in terms of two inverses.}
To compare the two terms in~\eqref{eq:comparison} it is enough to compare
solutions of two linear systems. Indeed, with $\ii^2=-1$ we have
\begin{equation}\label{eq:gidentity}
 g(x)=\ii\bigl((1+\ii x)^{-1}-(1-\ii x)^{-1}\bigr),
 \qquad 2^j=\beta^{4/3}y .
\end{equation}

Since $P_cLP_c$ vanishes on $\ker P_c$ and $g(0)=0$, we have
$g(\beta^{-2/3}P_cLP_c)P_c=g(\beta^{-2/3}P_cLP_c)$.
Thus we may multiply both inverses for $\beta^{-2/3}P_cLP_c$ by $P_c$ on the right.
For $\tau\in\{+1,-1\}$ define
\begin{equation}\label{eq:res}
 \begin{aligned}
 \CC_\tau&=(I+\tau\ii\beta^{-2/3}P_cLP_c)^{-1}P_c,&
 u_\tau&=(I+\tau\ii\beta^{4/3}yX)^{-1}Z,\\
 \chi_\tau&=\left[\CC_\tau V_j\bb{\RR(Z)}0\right]_0-V_j\RR(u_\tau),&
 v_\tau&=\beta^{2/3}\sqrt y\,Mu_\tau .
 \end{aligned}
\end{equation}

To see why $\chi_\tau$ measures the error we need, select the columns
indexed by $z$. Equation~\eqref{eq:columns} gives
\[
 \chi_\tau(\ket z\otimes I_D)
 =\bigl[\CC_\tau A_{c,z}VZ-A_{c,z} V(I+\tau\ii 2^jX)^{-1}Z\bigr]_0.
\]
Take the difference for $\tau=+1$ and $\tau=-1$ and use~\eqref{eq:gidentity}.
For $\chi_g=\ii(\chi_+-\chi_-)$ this gives
\begin{equation}\label{eq:chig}
 \chi_g(\ket z\otimes I_D)
 =\bigl[g(\beta^{-2/3}P_cLP_c)A_{c,z}VZ-A_{c,z} Vg(2^jX)Z\bigr]_0 .
\end{equation}
This is the component that survives $A_{c,z}^\dagger$ in~\eqref{eq:comparison}.
The auxiliary matrix $v_\tau$ lets us express the linear system using
the columns of both $\YY_{0,c}$ and $\YY_{1,c}$. Only $j$ enters the
definitions of $u_\tau,v_\tau$. The matrices $\CC_\tau,\chi_\tau$ may
depend on the entire label $c$.

\paragraph{Three subclaims.}
First, we substitute the compressed $u_\tau,v_\tau$ into the linear system
before applying the distinguisher. The residual $r_\tau$ measures the
error introduced by compression alone.

\begin{subclaim}[\hyperlink{proof-cl:residual.3}{Error due to compression}]\label{cl:residual}
Fix $\tau$ and $j$. Let $U_E$ and $U_R$ be independent, uniformly random
Clifford unitaries. Then there exists a residual $r_\tau$ such that
\begin{equation}\label{eq:residual}
 \begin{gathered}
 (I+\tau\ii\beta^{-2/3}L)\YY_{0,c}\RR(u_\tau)
 -\tau\ii\beta^{-1/3}\YY_{1,c} J\EE(v_\tau)
 =\bb{\RR(Z)}0+r_\tau ,\\
 \EU\ff{r_\tau}\le7\beta^{2/3}.
 \end{gathered}
\end{equation}
\end{subclaim}

\Needspace{9\baselineskip}
For a perfect distinguisher, $P_c V_j\YY_{0,c}=V_j\YY_{0,c}$ and
$P_c V_j\YY_{1,c}=0$. The next subclaim bounds the mean squared norm of
$\chi_\tau$ when $\cD$ makes mistakes. The last term accounts for those mistakes.
\begin{subclaim}[\hyperlink{proof-cl:projection.3}{Errors of the distinguisher}]\label{cl:projection}
Suppose that~\eqref{eq:D} holds. For each $\tau$, set $a_\tau=\Ec\ff{\chi_\tau}$. Then
\begin{equation}\label{eq:projection}
 a_\tau\le
 \frac{a_\tau}{2}+\frac12\Ec\ff{r_\tau}
 +(1+\beta^{-2/3})\sqrt{(1+\beta^2)\epsilon}\sqrt{8\beta^{-4/3}+4}.
\end{equation}
\end{subclaim}

Finally, take the difference of the two inverse operators as in~\eqref{eq:gidentity}.
Recombining the columns with $A_{c,z}^\dagger$ and averaging over $c$ gives
the comparison in~\eqref{eq:comparison}.

\begin{subclaim}[\hyperlink{proof-cl:average.3}{Comparison of $Q$ and $f(X)$}]\label{cl:average}
For any family of projections $(P_c)_c$,
\begin{equation}\label{eq:average}
 \ff{(QV-Vf(X))Z}\le 2\Ec\ff{\chi_+}+2\Ec\ff{\chi_-}.
\end{equation}
\end{subclaim}

\paragraph{Combining the subclaims.}
We bound the compression error in \scl{cl:projection} by averaging \scl{cl:residual} over $j$,
\[
 \Ec\ff{r_\tau}=\frac1q\sum_{j=1}^q\EU\ff{r_\tau}\le 7\beta^{2/3}.
\]
Substituting into~\eqref{eq:projection}, subtracting $a_\tau/2$ and using $\epsilon=\beta^4$ yields
\begin{align}
 \tfrac12 a_\tau
 &\le\tfrac72\beta^{2/3}
 +(1+\beta^{-2/3})\sqrt{(1+\beta^2)\beta^4}\sqrt{8\beta^{-4/3}+4},\notag\\
 a_\tau
 &\le 7\beta^{2/3}+2(2\beta^{-2/3})(\sqrt2\,\beta^2)(\sqrt{12}\,\beta^{-2/3})\notag\\
 &=(7+8\sqrt6)\beta^{2/3}\le27\beta^{2/3}.\label{eq:27}
\end{align}
For $Q$, \scl{cl:average} and~\eqref{eq:27} give
\[
 \ff{(QV-Vf(X))Z}\le 2a_++2a_-\le108\beta^{2/3}.
\]
For the implementation error, \eqref{eq:api-inner-norm} and $\ff{VZ}=d\le1$ give
\begin{align}
 \ff{(\Qt V-Vf(X))Z}
 &\le2\ff{(QV-Vf(X))Z}+2\ff{(\Qt-Q)VZ}\notag\\
 &\le216\beta^{2/3}+2\op{\Qt-Q}^2d
 \le216\beta^{2/3}+2\beta^{4/3}d
 \le218\beta^{2/3}.\label{eq:218}
\end{align}
By~\eqref{eq:weighted-norm}, this is exactly~\eqref{eq:f}.
\end{proof}

\psubclaim{cl:residual}
Fix $j,\tau$ and write $u=u_\tau$, $v=v_\tau$. We expand~\eqref{eq:residual}
in the two block rows indexed by $C$. In the upper row we compare
$\MM_c^\dagger J\EE(v)$ with $\RR(M^\dagger Jv)$. In the lower row we compare
$\MM_c\RR(u)$ with $\EE(Mu)$.

By~\eqref{eq:res} and~\eqref{eq:M},
\[
 u+\tau\ii\beta^{4/3}yXu=Z,\qquad
 v=\beta^{2/3}\sqrt y\,Mu,\qquad
 M^\dagger Jv=\beta^{2/3}\sqrt y\,M^\dagger JMu=\beta^{2/3}\sqrt y\,Xu .
\]
Here $u$ is $D\times D$ and $v$ is $2D\times D$, so both $\RR(u)$ and
$\EE(v)$ are $Ny\times ND$. Define the two errors by
\begin{equation}\label{eq:compression-errors}
 \begin{aligned}
 e_R&=\beta^{2/3}\sqrt y\,\MM_c\RR(u)-\EE(v)
     =\beta^{2/3}\sqrt y\,\bigl(\MM_c\RR(u)-\EE(Mu)\bigr),\\
 e_E&=\beta^{2/3}\sqrt y\,\MM_c^\dagger J\EE(v)-\beta^{4/3}y\,\RR(Xu)
     =\beta^{2/3}\sqrt y\,\bigl(\MM_c^\dagger J\EE(v)-\RR(M^\dagger Jv)\bigr).
 \end{aligned}
\end{equation}
Substitute~\eqref{eq:Y} into~\eqref{eq:residual}. Since $L$ acts as zero
on the upper block and as $J$ on the lower block, we obtain
\begin{align*}
 \bb{\RR(Z)}0+r_\tau
 &=\bb{\RR(u)}{(I+\tau\ii\beta^{-2/3}J)\beta\sqrt y\,\MM_c\RR(u)}
   -\tau\ii\beta^{-1/3}\bb{-\beta\sqrt y\,\MM_c^\dagger J\EE(v)}{J\EE(v)}\\
 &=\bb{\RR(u)+\tau\ii\beta^{2/3}\sqrt y\,\MM_c^\dagger J\EE(v)}
       {\beta\sqrt y\,\MM_c\RR(u)+\tau\ii\beta^{-1/3}J
        \bigl(\beta^{2/3}\sqrt y\,\MM_c\RR(u)-\EE(v)\bigr)}\\
 &=\bb{\RR(u+\tau\ii\beta^{4/3}yXu)+\tau\ii e_E}
       {\beta\sqrt y\,\MM_c\RR(u)+\tau\ii\beta^{-1/3}Je_R}.
\end{align*}
The first term in the upper block is $\RR(Z)$. Subtracting it leaves
\begin{equation}\label{eq:res-rows}
 r_\tau=\bb{\tau\ii e_E}{\beta\sqrt y\,\MM_c\RR(u)+\tau\ii\beta^{-1/3}Je_R}.
\end{equation}
The squared Frobenius norms of the two block rows add. In the lower row we
use $\ff{B+B'}\le 2\ff B+2\ff{B'}$ and $J^\dagger J=I$, obtaining
\begin{align*}
 \ff{r_\tau}
 &=\ff{e_E}+\ff{\beta\sqrt y\,\MM_c\RR(u)+\tau\ii\beta^{-1/3}Je_R}\\
 &\le\ff{e_E}+2\ff{\beta\sqrt y\,\MM_c\RR(u)}+2\beta^{-2/3}\ff{e_R}.
\end{align*}
Averaging over the two Clifford unitaries gives
\begin{equation}\label{eq:res-bound}
 \EU\ff{r_\tau}\le\EU\ff{e_E}
 +2\EU\ff{\beta\sqrt y\,\MM_c\RR(u)}+2\beta^{-2/3}\EU\ff{e_R}.
\end{equation}

\paragraph{A second-moment bound.}
Both errors in~\eqref{eq:compression-errors} involve a rescaled projection
minus its mean. For a rank-$\ell_0$ projection $\Pi$ on $\mathbb C^D$,
$1\le\ell_0\le D$, and a uniform Clifford unitary $U$, put
$K_U=(D/\ell_0)U^\dagger\Pi U-I_D$. Its eigenvalues are
$D/\ell_0-1$ with multiplicity $\ell_0$ and $-1$ with multiplicity $D-\ell_0$.
By the Clifford $2$-design property~\cite[Theorem 1]{DCEL09},
$\E_U K_U^{\otimes2}$ equals the Haar average. This average commutes with
every tensor square of a unitary and hence has the form $aI+b\SWAP$ by
Schur--Weyl duality.
Taking traces against $I$ and $\SWAP$, and using
$\tr(\SWAP(B\otimes B'))=\tr(BB')$, gives
\begin{align*}
 D^2a+Db&=\E_U(\tr K_U)^2=0,\\
 Da+D^2b&=\E_U\tr(K_U^2)
 =\ell_0(D/\ell_0-1)^2+(D-\ell_0)=D(D-\ell_0)/\ell_0 .
\end{align*}
Substituting $a=-b/D$ from the first equation into the second gives
\[
 (D^2-1)b=\frac{D(D-\ell_0)}{\ell_0},\qquad
 \E_U K_U^{\otimes2}
 =\frac{D(D-\ell_0)}{\ell_0(D^2-1)}\left(\SWAP-\frac I D\right).
\]
Since $K_U$ is Hermitian, the matrix element between $\bra{x,w}$ and
$\ket{w,x}$ is a second moment. For $x,w\in\mathbb C^D$ we obtain
\begin{align*}
 \E_U|\langle x|K_U|w\rangle|^2
 &=\bra{x,w}\bigl(\E_U K_U^{\otimes2}\bigr)\ket{w,x}\\
 &=\frac{D(D-\ell_0)}{\ell_0(D^2-1)}
 \left(\op x^2\op w^2-\frac{|\langle x|w\rangle|^2}{D}\right)
 \le\frac{\op x^2\op w^2}{\ell_0}.
\end{align*}
The inequality drops the subtracted term and uses $D(D-\ell_0)\le D^2-1$.
Let $H$ have $D$ columns and $B$ have $D$ rows, both fixed independently of $U$.
Taking $\ket x=H^\dagger\ket h$ and $\ket w=B\ket k$ and summing over $h,k$ gives
\begin{equation}\label{eq:moment}
 \E_U\ff{H K_U B}
 =\sum_{h,k}\E_U|\bra h H K_U B\ket k|^2
 \le\frac1{\ell_0}\sum_{h,k}\op{H^\dagger\ket h}^2\op{B\ket k}^2
 =\frac{\ff H\ff B}{\ell_0}.
\end{equation}
On the $E$ side, the compression leaves the qubit $A$ untouched.
Write $\ket x=\sum_a\ket a\ket{x_a}$ and $\ket w=\sum_a\ket a\ket{w_a}$
in $\mathbb C^2\otimes\mathbb C^D$. The same $K_U$ occurs for both values of $a$.
Cauchy--Schwarz on the sum over $a$ gives
\begin{align*}
 \E_U|\bra x(I_A\otimes K_U)\ket w|^2
 &=\E_U\left|\sum_{a=0}^1\bra{x_a}K_U\ket{w_a}\right|^2
 \le 2\sum_{a=0}^1\E_U|\bra{x_a}K_U\ket{w_a}|^2\\
 &\le\frac2{\ell_0}\sum_{a=0}^1\op{x_a}^2\op{w_a}^2
 \le\frac2{\ell_0}\op x^2\op w^2 .
\end{align*}
Summing over entries as in~\eqref{eq:moment}, now with $2D$ columns in $H$
and $2D$ rows in $B$, gives
\[
 \E_U\ff{H(I_A\otimes K_U)B}\le\frac2{\ell_0}\ff H\ff B .
\]

\paragraph{The two compression errors.}
Write $\E_r=N_R^{-1}\sum_r$ and $\E_{z_E}=N_E^{-1}\sum_{z_E}$ for uniform
averages over block indices. These averages arise from the normalizations
in~\eqref{eq:lifts}. The branch probabilities in Algorithm~2 are still given
by~\eqref{eq:branch}. Put
\[
 B_r=N_RR_r^\dagger R_r,\qquad B'_{z_E}=N_E\Ez^\dagger\Ez .
\]
For fixed $U_R,U_E$, the selected rows partition the rows of $U_R$ and
$I_A\otimes U_E$, respectively. Thus
\begin{equation}\label{eq:complete}
 \E_r B_r=\sum_r R_r^\dagger R_r=I_D,\qquad
 \E_{z_E}B'_{z_E}=\sum_{z_E}\Ez^\dagger\Ez=I_{2D}.
\end{equation}
In particular, for $B$ with $D$ or $2D$ rows, respectively,
\begin{align*}
 \ff{\RR(B)}&=\frac1{N_E}\sum_{z_E,r}\ff{R_r B}
 =\tr\!\left(B^\dagger\Big(\sum_rR_r^\dagger R_r\Big)B\right)=\ff B,\\
 \ff{\EE(B)}&=\frac1{N_R}\sum_{z_E,r}\ff{\Ez B}
 =\tr\!\left(B^\dagger\Big(\sum_{z_E}\Ez^\dagger\Ez\Big)B\right)=\ff B .
\end{align*}

First take $B$ with $D$ rows, fixed independently of the Clifford unitaries.
By~\eqref{eq:Mtilde} and~\eqref{eq:lifts}, the $z$ block of $\MM_c\RR(B)$ is
\[
 \frac{\sqrt N}{\sqrt{N_E}}\Ez M R_r^\dagger R_r B
 =\sqrt{N_R}\,\Ez M R_r^\dagger R_r B
 =\frac1{\sqrt{N_R}}\Ez M B_r B .
\]
Subtracting the corresponding block of $\EE(MB)$ gives
\[
 \MM_c\RR(B)-\EE(MB)
 =\frac1{\sqrt{N_R}}\sum_z\prj z\otimes\Ez M(B_r-I)B .
\]
The blocks are orthogonal in the Frobenius inner product. Sum their squared norms
over $z_E$ using~\eqref{eq:complete}. Since $N_R=D/y$, for each $r$ we have
$B_r-I=K_{U_R}$ with
$\Pi=\prj r\otimes I_y$ of rank $y$, so~\eqref{eq:moment} gives
\begin{align}
 \EU\ff{\MM_c\RR(B)-\EE(MB)}
 &=\EU\E_r\sum_{z_E}\ff{\Ez M(B_r-I)B}\notag\\
 &=\E_{U_R,r}\ff{M(B_r-I)B}
 \le\frac{\ff M\ff B}{y}=\frac{\ff B}{y}.\label{eq:right}
\end{align}
Now take $B$ with $2D$ rows, again fixed independently of the Clifford unitaries.
Since $J$ acts on $A$, we have $\Ez^\dagger J\Ez=J\Ez^\dagger\Ez$.
The $z$ block of $\MM_c^\dagger J\EE(B)$ is therefore
\[
 \frac{\sqrt N}{\sqrt{N_R}}R_r M^\dagger\Ez^\dagger J\Ez B
 =\sqrt{N_E}\,R_r M^\dagger J\Ez^\dagger\Ez B
 =\frac1{\sqrt{N_E}}R_r M^\dagger J B'_{z_E}B .
\]
Subtracting the corresponding block of $\RR(M^\dagger JB)$ gives
\[
 \MM_c^\dagger J\EE(B)-\RR(M^\dagger JB)
 =\frac1{\sqrt{N_E}}\sum_z\prj z\otimes R_r M^\dagger J(B'_{z_E}-I)B .
\]
This time we sum over $r$ using~\eqref{eq:complete}. Since $N_E=D/(y/2)$, for each $z_E$ we have
$B'_{z_E}-I=I_A\otimes K_{U_E}$ with $\Pi=\prj{z_E}\otimes I_{y/2}$ of rank $y/2$.
The bound for the untouched qubit and $\ff{M^\dagger J}=\ff M=1$ give
\begin{align}
 \EU\ff{\MM_c^\dagger J\EE(B)-\RR(M^\dagger JB)}
 &=\EU\E_{z_E}\sum_r\ff{R_r M^\dagger J(B'_{z_E}-I)B}\notag\\
 &=\E_{U_E,z_E}\ff{M^\dagger J(B'_{z_E}-I)B}\notag\\
 &\le\frac{2\ff{M^\dagger J}\ff B}{y/2}=\frac{4\ff B}{y}.\label{eq:left}
\end{align}

For the middle term of~\eqref{eq:res-bound}, we need the size of $\MM_c\RR(B)$
itself for $B$ with $D$ rows. The error in~\eqref{eq:right} is orthogonal to
$\EE(MB)$ even for fixed Clifford unitaries. Indeed, using~\eqref{eq:complete} first
for $z_E$ and then for $r$ gives
\begin{align*}
 &\tr\bigl(\EE(MB)^\dagger(\MM_c\RR(B)-\EE(MB))\bigr)\\
 &\qquad=\E_r\sum_{z_E}\tr\bigl(B^\dagger M^\dagger\Ez^\dagger\Ez M(B_r-I)B\bigr)\\
 &\qquad=\E_r\tr\bigl(B^\dagger M^\dagger M(B_r-I)B\bigr)
 =\tr\bigl(B^\dagger M^\dagger M(\E_r B_r-I)B\bigr)=0 .
\end{align*}
Thus the squared norm of $\MM_c\RR(B)$ is the sum of the squared norms
of $\EE(MB)$ and the error. Using $\ff{\EE(MB)}=\ff{MB}$ and applying
\eqref{eq:right} for $B$ independent of the random unitaries gives
\begin{equation}\label{eq:size}
 \EU\ff{\MM_c\RR(B)}
 =\ff{MB}+\EU\ff{\MM_c\RR(B)-\EE(MB)}
 \le\ff{MB}+\ff B/y .
\end{equation}

\paragraph{Applying the bounds to $u$ and $v$.}
For fixed $j,\tau$, both matrices are independent of $U_E,U_R$.
In the eigenbasis of $X$,~\eqref{eq:res} gives
\[
 u\vv=\frac{\sqrt{|s_i|}}{1+\tau\ii\beta^{4/3}ys_i}\vv,\qquad
 \op{u\vv}^2=\frac{|s_i|}{1+(\beta^{4/3}ys_i)^2}.
\]
For the sum we drop the squared term in the denominator. For the maximum
we use $1+x^2\ge2|x|$ with $x=\beta^{4/3}ys_i$. Thus
\begin{equation}\label{eq:u}
 \ff u=\sum_i\op{u\vv}^2\le\sum_i|s_i|=d\le1,\qquad
 \op u^2=\max_i\op{u\vv}^2\le\frac1{2\beta^{4/3}y}.
\end{equation}
The operator norm bound gives
\[
 \ff{Mu}\le\ff M\op u^2\le\frac1{2\beta^{4/3}y},\qquad
 \ff v=\beta^{4/3}y\ff{Mu}\le\tfrac12 .
\]
Apply~\eqref{eq:right} to $e_R$ and~\eqref{eq:left} to $e_E$
in~\eqref{eq:compression-errors}. For the remaining term use~\eqref{eq:size} with $B=u$.
\begin{align}
 \EU\ff{e_R}
 &=\beta^{4/3}y\,\EU\ff{\MM_c\RR(u)-\EE(Mu)}\notag\\
 &\le\beta^{4/3}y\frac{\ff u}{y}
 =\beta^{4/3}\ff u\le\beta^{4/3},\label{eq:eR}\\
 \EU\ff{e_E}
 &=\beta^{4/3}y\,\EU\ff{\MM_c^\dagger J\EE(v)-\RR(M^\dagger Jv)}\notag\\
 &\le\beta^{4/3}y\frac{4\ff v}{y}
 =4\beta^{4/3}\ff v\le2\beta^{4/3},\label{eq:eE}\\
 \EU\ff{\beta\sqrt y\,\MM_c\RR(u)}
 &\le\beta^2 y\left(\ff{Mu}+\frac{\ff u}{y}\right)\notag\\
 &\le\frac{\beta^2 y}{2\beta^{4/3}y}+\beta^2d
 =\tfrac12\beta^{2/3}+\beta^2d .\label{eq:input}
\end{align}
Substituting~\eqref{eq:eE}, \eqref{eq:input}, and~\eqref{eq:eR}
into~\eqref{eq:res-bound} and using $d,\beta\le1$ gives
\begin{align*}
 \EU\ff{r_\tau}
 &\le 2\beta^{4/3}+2\bigl(\tfrac12\beta^{2/3}+\beta^2d\bigr)
 +2\beta^{-2/3}\beta^{4/3}\\
 &=2\beta^{4/3}+3\beta^{2/3}+2\beta^2d\le7\beta^{2/3}.\qedhere
\end{align*}
\end{proof}

\psubclaim{cl:projection}
Fix $\tau$ and write $(\chi,u,v)=(\chi_\tau,u_\tau,v_\tau)$.
We express $\chi$ in terms of $r_\tau$ and the two errors made by $\cD$.
Taking the Frobenius inner product with $\chi$ lets us apply the
probability bound~\eqref{eq:D} while keeping the factors $Ny$ inside the average over $c$.

For each $c$, define $E_0,E_1$ using $P_c$ and the unnormalized matrices in~\eqref{eq:Y}.
\begin{equation}\label{eq:proj-errors}
 E_0=(I-P_c)V_j\YY_{0,c},\qquad E_1=P_c V_j\YY_{1,c} .
\end{equation}
The conditional states use the normalized $Y_{b,c}=\YY_{b,c}/\sqrt{Ny(1+\beta^2)}$.
On inputs prepared by $V_j$, the map $\mathsf{add}_c$ in~\eqref{eq:unitary} sends $\ket0_F$ to $\ket c_F$
before $U_{\cD}$ is applied. By the definition of $P_c$ in~\eqref{eq:P} and the projection identities
$P_c^2=P_c$ and $(I-P_c)^2=I-P_c$, we obtain
\begin{align*}
 \Pr[\cD(\prj c_F\otimes\iota_jY_{0,c}Y_{0,c}^\dagger\iota_j^\dagger)=1]
 &=\tr((I-P_c)V_jY_{0,c}Y_{0,c}^\dagger V_j^\dagger)\\
 &=\ff{(I-P_c)V_jY_{0,c}}=\frac{\ff{E_0}}{Ny(1+\beta^2)},\\
 \Pr[\cD(\prj c_F\otimes\iota_jY_{1,c}Y_{1,c}^\dagger\iota_j^\dagger)=0]
 &=\tr(P_c V_jY_{1,c}Y_{1,c}^\dagger V_j^\dagger)\\
 &=\ff{P_c V_jY_{1,c}}=\frac{\ff{E_1}}{Ny(1+\beta^2)} .
\end{align*}
Averaging the sum over $c$ gives the error probabilities on $\sigma_0,\sigma_1$
by~\eqref{eq:Y}. We bound their sum using~\eqref{eq:D}.
\begin{align}
 \Ec\frac{\ff{E_0}+\ff{E_1}}{Ny(1+\beta^2)}
 &=\Pr[\cD(\sigma_0)=1]+\Pr[\cD(\sigma_1)=0]\notag\\
 &=1-\bigl(\Pr[\cD(\sigma_0)=0]-\Pr[\cD(\sigma_1)=0]\bigr)
 \le\epsilon.\label{eq:wrong}
\end{align}

\paragraph{Expressing $\chi$ in terms of the three errors.}
The operator $P_cLP_c$ is Hermitian and commutes with $P_c$.
Each eigenvalue $x$ of $P_cLP_c$ satisfies $|1+\tau\ii\beta^{-2/3}x|\ge1$.
It follows from~\eqref{eq:res} that
\[
 \op{\CC_\tau}\le1,\qquad \CC_\tau P_c=\CC_\tau,\qquad
 \CC_\tau+\tau\ii\beta^{-2/3}\CC_\tau L P_c
 =\CC_\tau(I+\tau\ii\beta^{-2/3}P_cLP_c)=P_c .
\]
To isolate $E_0$, split $L=L P_c+L(I-P_c)$ in the first factor of~\eqref{eq:residual}
after multiplying by $\CC_\tau$. The preceding identity gives
\begin{align*}
 \CC_\tau(I+\tau\ii\beta^{-2/3}L)-I
 &=\CC_\tau+\tau\ii\beta^{-2/3}\CC_\tau L P_c-I
   +\tau\ii\beta^{-2/3}\CC_\tau L(I-P_c)\\
 &=P_c-I+\tau\ii\beta^{-2/3}\CC_\tau L(I-P_c)\\
 &=(\tau\ii\beta^{-2/3}\CC_\tau L-I)(I-P_c).
\end{align*}
For $E_1$ we have $\CC_\tau V_j\YY_{1,c}=\CC_\tau P_c V_j\YY_{1,c}=\CC_\tau E_1$.
Multiply~\eqref{eq:residual} by $\CC_\tau V_j$ on the left, use $V_jL=LV_j$,
and subtract $V_j\YY_{0,c}\RR(u)$ to obtain
\begin{align*}
 \CC_\tau V_j\bb{\RR(Z)}0-V_j\YY_{0,c}\RR(u)
 &=\bigl(\CC_\tau(I+\tau\ii\beta^{-2/3}L)-I\bigr)V_j\YY_{0,c}\RR(u)\\
 &\quad-\tau\ii\beta^{-1/3}\CC_\tau V_j\YY_{1,c} J\EE(v)-\CC_\tau V_j r_\tau\\
 &=(\tau\ii\beta^{-2/3}\CC_\tau L-I)E_0\RR(u)\\
 &\quad-\tau\ii\beta^{-1/3}\CC_\tau E_1J\EE(v)-\CC_\tau V_j r_\tau .
\end{align*}
By~\eqref{eq:Y}, $[V_j\YY_{0,c}\RR(u)]_0=V_j\RR(u)$, so the upper block on the left
is exactly $\chi$. Thus
\begin{equation}\label{eq:chi}
 \chi=\left[(\tau\ii\beta^{-2/3}\CC_\tau L-I)E_0\RR(u)
 -\tau\ii\beta^{-1/3}\CC_\tau E_1J\EE(v)-\CC_\tau V_j r_\tau\right]_0 .
\end{equation}

\paragraph{Bounding the three terms in~\eqref{eq:chi}.}
Take the Frobenius inner product of $\chi$ with the right-hand side.
To separate $E_b$ from the other factors, take $H=\RR(u)$ for $b=0$
and $H=J\EE(v)$ for $b=1$. Each $H$ has size $Ny\times ND$, so
$H\chi^\dagger[B]_0$ has the size of $E_b^\dagger$ for either left factor $B$.
Since $[B E_b H]_0=[B]_0 E_b H$ and $\op{[B]_0}\le\op B$,
cyclicity of the trace and Cauchy--Schwarz give
\begin{align*}
 \left|\tr(\chi^\dagger[B E_b H]_0)\right|
 &=\left|\tr(E_b H\chi^\dagger[B]_0)\right|\\
 &\le\nf{E_b^\dagger}\nf{H\chi^\dagger[B]_0}
 \le\nf{E_b}\nf{H\chi^\dagger}\op B .
\end{align*}
For $E_0$ we use $\op{\CC_\tau L}\le1$, and for $E_1$ we use $\op{\CC_\tau}\le1$
and $J^\dagger J=I$. For $r_\tau$ we use $\op{\CC_\tau V_j}\le1$ directly. This gives
\begin{align*}
 \left|\tr\!\left(\chi^\dagger[(\tau\ii\beta^{-2/3}\CC_\tau L-I)E_0\RR(u)]_0\right)\right|
 &\le(1+\beta^{-2/3})\nf{E_0}\nf{\RR(u)\chi^\dagger},\\
 \beta^{-1/3}\left|\tr\bigl(\chi^\dagger[\CC_\tau E_1J\EE(v)]_0\bigr)\right|
 &\le\beta^{-1/3}\nf{E_1}\nf{\EE(v)\chi^\dagger},\\
 \left|\tr\bigl(\chi^\dagger[\CC_\tau V_j r_\tau]_0\bigr)\right|
 &\le\nf\chi\nf{r_\tau}\le\tfrac12\ff\chi+\tfrac12\ff{r_\tau}.
\end{align*}
By~\eqref{eq:chi}, the sum of these three upper bounds controls
$\tr(\chi^\dagger\chi)$ for each $c$. Explicitly,
\begin{align*}
 \ff\chi
 &\le(1+\beta^{-2/3})\nf{E_0}\nf{\RR(u)\chi^\dagger}
     +\beta^{-1/3}\nf{E_1}\nf{\EE(v)\chi^\dagger}\\
 &\qquad+\tfrac12\ff\chi+\tfrac12\ff{r_\tau}.
\end{align*}
Since $Ny$ depends on $j$, we divide each $\nf{E_b}$ by $\sqrt{Ny}$ and
multiply its partner by $\sqrt{Ny}$ before averaging. Using
$\beta^{-1/3}\le1+\beta^{-2/3}$, we get
\begin{align*}
 a_\tau=\Ec\ff{\chi}
 &\le\tfrac12 a_\tau+\tfrac12\Ec\ff{r_\tau}\\
 &\quad+(1+\beta^{-2/3})\Ec\left[
  \frac{\nf{E_0}}{\sqrt{Ny}}\sqrt{Ny}\,\nf{\RR(u)\chi^\dagger}
 +\frac{\nf{E_1}}{\sqrt{Ny}}\sqrt{Ny}\,\nf{\EE(v)\chi^\dagger}\right].
\end{align*}
Applying Cauchy--Schwarz jointly to the sum over $b$ and the average over $c$ gives
\begin{align}
 a_\tau
 &\le\tfrac12a_\tau+\tfrac12\Ec\ff{r_\tau}
 +(1+\beta^{-2/3})\sqrt{\Ec\frac{\ff{E_0}+\ff{E_1}}{Ny}}\notag\\
 &\hspace{32mm}\cdot
 \sqrt{\Ec\!\left[Ny\left(\ff{\RR(u)\chi^\dagger}+\ff{\EE(v)\chi^\dagger}\right)\right]} .
 \label{eq:cs}
\end{align}
For the first square root,~\eqref{eq:wrong} gives
\[
 \sqrt{\Ec\frac{\ff{E_0}+\ff{E_1}}{Ny}}
 \le\sqrt{(1+\beta^2)\epsilon}.
\]

\paragraph{The two products in the second square root of~\eqref{eq:cs}.}
The projection $P_c$ can depend on both Clifford unitaries. To apply the
moment bound~\eqref{eq:moment} from the proof of \scl{cl:residual}, we first
bound both products uniformly in $P_c$. For $B'\in\{\RR(u),\EE(v)\}$,
expand $\chi$ using~\eqref{eq:res}.
The maps inserting and selecting the $C=0$ block row both have norm one.
Since $V_j$ is an isometry and $\op{\CC_\tau}\le1$, we obtain
\begin{align}
 B'\chi^\dagger
 &=B'\RR(Z)^\dagger\left[\CC_\tau V_j\bb I0\right]_0^\dagger
   -B'\RR(u)^\dagger V_j^\dagger,\notag\\
 \nf{B'\chi^\dagger}
 &\le\nf{B'\RR(Z)^\dagger}+\nf{B'\RR(u)^\dagger},\notag\\
 \ff{B'\chi^\dagger}
 &\le2\ff{B'\RR(Z)^\dagger}+2\ff{B'\RR(u)^\dagger}.\label{eq:product}
\end{align}
Fix $j$. For $Z'\in\{Z,u\}$ we will use both the operator norm and the
Frobenius norm of $uZ'^\dagger$. This product is diagonal in the eigenbasis of $X$, with
\[
 \left|\bra{v_i}uZ'^\dagger\vv\right|=
 \begin{cases}
 |s_i|/\sqrt{1+(\beta^{4/3}ys_i)^2} & (Z'=Z),\\
 |s_i|/(1+(\beta^{4/3}ys_i)^2) & (Z'=u)
 \end{cases}
 \le\min\!\left\{|s_i|,\frac1{\beta^{4/3}y}\right\}.
\]
The second bound controls the maximum. Multiplying the two bounds controls
the square of each entry. Together with~\eqref{eq:u} and $\ff Z=d$, this gives
\begin{equation}\label{eq:uz}
 \op{uZ'^\dagger}\le\frac1{\beta^{4/3}y},\qquad
 \ff{uZ'^\dagger}\le\sum_i\frac{|s_i|}{\beta^{4/3}y}
 \le\frac1{\beta^{4/3}y},\qquad \ff{Z'}\le d\le1 .
\end{equation}

For $B'=\EE(v)$, the $z$ block of $\EE(v)\RR(Z')^\dagger$ is
$\Ez vZ'^\dagger R_r^\dagger/\sqrt N$. Completeness~\eqref{eq:complete}
removes $\Ez$ on the left and then $R_r^\dagger$ on the right.
Using $v=\beta^{2/3}\sqrt y\,Mu$ and the operator norm bound in~\eqref{eq:uz} gives
\begin{align}
 N\ff{\EE(v)\RR(Z')^\dagger}
 &=\sum_{z_E,r}\ff{\Ez vZ'^\dagger R_r^\dagger}
 =\sum_r\ff{vZ'^\dagger R_r^\dagger}
 =\ff{vZ'^\dagger}\notag\\
 &=\beta^{4/3}y\ff{MuZ'^\dagger}
 \le\beta^{4/3}y\ff M\op{uZ'^\dagger}^2
 \le\frac1{\beta^{4/3}y}.\label{eq:ER}
\end{align}

For $B'=\RR(u)$, the same $R_r$ occurs on both sides. Summing the identical
terms over $z_E$ leaves a factor $N/N_E=N_R$. Moving each $R_r^\dagger R_r$
inside the trace and replacing it by $B_r/N_R$ yields
\begin{align*}
 N\ff{\RR(u)\RR(Z')^\dagger}
 &=\frac{N}{N_E^2}\sum_{z_E,r}\ff{R_r u Z'^\dagger R_r^\dagger}\\
 &=N_R\sum_r\tr\bigl((u^\dagger R_r^\dagger R_r u)
                   (Z'^\dagger R_r^\dagger R_r Z')\bigr)\\
 &=\E_r\tr\bigl((u^\dagger B_r u)(Z'^\dagger B_r Z')\bigr).
\end{align*}
Put $D_r=B_r-I$. By~\eqref{eq:complete}, $\E_r D_r=0$ for every $U_R$.
When we expand both copies of $B_r=I+D_r$, the linear terms therefore satisfy
\[
 \tr\bigl((u^\dagger(\E_r D_r)u)(Z'^\dagger Z')\bigr)
 +\tr\bigl((u^\dagger u)(Z'^\dagger(\E_r D_r)Z')\bigr)=0 .
\]
The constant and quadratic terms give
\begin{align}
 N\ff{\RR(u)\RR(Z')^\dagger}
 &=\tr\bigl((u^\dagger u)(Z'^\dagger Z')\bigr)
  +\E_r\tr\bigl((u^\dagger D_r u)(Z'^\dagger D_r Z')\bigr)\notag\\
 &=\ff{uZ'^\dagger}
  +\E_r\tr\bigl((u^\dagger D_r u)(Z'^\dagger D_r Z')\bigr).
 \label{eq:expand}
\end{align}
For the quadratic term, both factors inside the trace are Hermitian.
For each fixed $r$, $D_r=K_{U_R}$ for the rank-$y$ projection
$\prj r\otimes I_y$. Applying~\eqref{eq:moment} with $B\in\{u,Z'\}$
and $H=B^\dagger$ and then averaging over $r$ gives
\[
 \E_{U_R,r}\ff{B^\dagger D_r B}
 \le\frac{\ff{B^\dagger}\ff B}{y}=\frac{(\ff B)^2}{y}\le\frac1y .
\]
Average~\eqref{eq:expand} over the Clifford unitaries. Bound the constant term
by~\eqref{eq:uz} and the quadratic term by Cauchy--Schwarz for the
Frobenius inner product and then for the average over $U_R,r$. We obtain
\begin{align}
 \EU N\ff{\RR(u)\RR(Z')^\dagger}
 &\le \frac1{\beta^{4/3}y}
 +\E_{U_R,r}\bigl[\nf{u^\dagger D_r u}\nf{Z'^\dagger D_r Z'}\bigr]\notag\\
 &\le \frac1{\beta^{4/3}y}
 +\sqrt{\E_{U_R,r}\ff{u^\dagger D_r u}\ \E_{U_R,r}\ff{Z'^\dagger D_r Z'}}\notag\\
 &\le\frac1{\beta^{4/3}y}+\frac1y .\label{eq:RR}
\end{align}
Multiply~\eqref{eq:product} by $Ny$ and average at fixed $j$. We apply
\eqref{eq:RR} to the two products with $\RR(u)$ on the left and
\eqref{eq:ER} to the two products with $\EE(v)$ on the left.
\begin{align*}
 \EU Ny\ff{\RR(u)\chi^\dagger}
 &\le2y\EU N\bigl(\ff{\RR(u)\RR(Z)^\dagger}+\ff{\RR(u)\RR(u)^\dagger}\bigr)\\
 &\le4y\left(\frac1{\beta^{4/3}y}+\frac1y\right)=4\beta^{-4/3}+4,\\
 \EU Ny\ff{\EE(v)\chi^\dagger}
 &\le2y\EU N\bigl(\ff{\EE(v)\RR(Z)^\dagger}+\ff{\EE(v)\RR(u)^\dagger}\bigr)\\
 &\le4y\frac1{\beta^{4/3}y}=4\beta^{-4/3}.
\end{align*}
These bounds hold for each $j$, so averaging their sum over $j$ yields
\[
 \Ec\!\left[Ny\left(\ff{\RR(u)\chi^\dagger}+\ff{\EE(v)\chi^\dagger}\right)\right]
 \le\frac1q\sum_{j=1}^q(4\beta^{-4/3}+4+4\beta^{-4/3})=8\beta^{-4/3}+4 .
\]
Substitute this bound and~\eqref{eq:wrong} into~\eqref{eq:cs} to conclude
\[
 a_\tau\le\tfrac12 a_\tau+\tfrac12\Ec\ff{r_\tau}
 +(1+\beta^{-2/3})\sqrt{(1+\beta^2)\epsilon}\sqrt{8\beta^{-4/3}+4}.\qedhere
\]
\end{proof}

\Needspace{11\baselineskip}

\psubclaim{cl:average}
Fix $c$. Our goal is to recover the summands of~\eqref{eq:comparison}
from the $C=0$ components in~\eqref{eq:chig}. Write
$\chi_{g,z}=\chi_g(\ket z\otimes I_D)$.
Since $A_{c,z}$ has range in the $C=0$ subspace, its adjoint annihilates
the $C=1$ block. Thus for every $B$ of compatible size,
\[
 A_{c,z}^\dagger\bb{{[B]_0}}0
 =A_{c,z}^\dagger(\prj0_C\otimes I)B=A_{c,z}^\dagger B .
\]
Apply this identity to the right-hand side of~\eqref{eq:chig}.
After summing over $z$, use $\sum_z A_{c,z}^\dagger A_{c,z}=I$ from~\eqref{eq:branches}
in the second term. This gives
\begin{align*}
 \sum_z A_{c,z}^\dagger\bb{\chi_{g,z}}0
 &=\sum_z A_{c,z}^\dagger g(\beta^{-2/3}P_cLP_c)A_{c,z}VZ
    -\left(\sum_z A_{c,z}^\dagger A_{c,z}\right)Vg(2^jX)Z\\
 &=\sum_z A_{c,z}^\dagger g(\beta^{-2/3}P_cLP_c)A_{c,z}VZ - Vg(2^jX)Z .
\end{align*}
Average over $c$. The first term gives $QVZ$ by~\eqref{eq:Q}, and the
second depends on $c$ only through $j$, which is uniform.
\begin{align}
 \Ec\sum_z A_{c,z}^\dagger\bb{\chi_{g,z}}0
 &=\Ec\sum_z A_{c,z}^\dagger g(\beta^{-2/3}P_cLP_c)A_{c,z}VZ
    -V\bigl(\Ec g(2^jX)\bigr)Z\notag\\
 &=QVZ-V\left(\frac1q\sum_{j=1}^q g(2^jX)\right)Z=(QV-Vf(X))Z .
 \label{eq:recombine}
\end{align}
For fixed $c$, order the records as $z_1,\ldots,z_N$. Stack the matrices
$\chi_{g,z}$ vertically, adjoining a zero $C=1$ block to each one.
The row operator acting on this stack has squared norm
\[
 \op{(A_{c,z_1}^\dagger\ \cdots\ A_{c,z_N}^\dagger)}^2
 =\op{\sum_z A_{c,z}^\dagger A_{c,z}}=1 .
\]
The squared Frobenius norm of the stack equals the sum of the squared
norms of its blocks, which also equals $\ff{\chi_g}$ since the $\chi_{g,z}$
partition the columns of $\chi_g$. Hence
\[
 \ff{\sum_z A_{c,z}^\dagger\bb{\chi_{g,z}}0}
 \le\sum_z\ff{\chi_{g,z}}=\ff{\chi_g}.
\]
Apply Jensen's inequality to~\eqref{eq:recombine}, then the bound for
fixed $c$, and finally $\ff{B-B'}\le2\ff B+2\ff{B'}$ with $B=\chi_+$ and $B'=\chi_-$.
\begin{align*}
 \ff{(QV-Vf(X))Z}
 &\le\Ec\ff{\sum_z A_{c,z}^\dagger\bb{\chi_{g,z}}0}
 \le\Ec\ff{\chi_g}\\
 &=\Ec\ff{\chi_+-\chi_-}
 \le2\Ec\ff{\chi_+}+2\Ec\ff{\chi_-}.\qedhere
\end{align*}
\end{proof}

\pdfbookmark[1]{Statement on the Use of AI}{ai-use}
\section*{Statement on the Use of AI}

We first explored the amplification of weak EFI pairs with GPT-6.2 Astra. We believe that
the main idea behind the general amplification procedure presented in
this paper came from GPT-6.3 Astra.

We made extensive use of GPT-6.3 Astra in developing the construction and
its security proof, as well as in writing and revising this manuscript. We
discussed individual steps of the proof with the model and rewrote
them to clarify the argument and deepen our understanding. We also
used multiple AI agents to check the mathematical arguments and the
consistency of the notation.
At the time of this preliminary release, we are still checking the details of the proof of the amplification theorem.

\Needspace{12\baselineskip}
\pdfbookmark[1]{References}{bib}

\clearpage

\appendix
\section{Fixed-length implementation of the estimator}\label{sec:api}

\begin{proof}[Proof of Lemma~\ref{lem:api}]
We implement $\mathcal M$ as a uniform mixture of two binary projective
measurements on a larger space. We then apply Steps~1--4 of Zhandry's
procedure~\cite[Section~6.2]{Zha20} with the repetition count specified below.

\paragraph{A mixture of projective measurements.}
Let $\Pi$ project onto the subspace where the work register $\mathrm{aux}$ is zero.
Let $\Pi'$ be the projection corresponding to outcome $1$ after applying $U$.
Writing $I_{\rm in}$ for the identity on the input, we have
\[
 \Pi=I_{\rm in}\otimes\prj0_{\rm aux},\qquad
 \Pi'=U^\dagger\Pi_{\rm out=1}U,\qquad
 \Pi\Pi'\Pi=M_1\otimes\prj0_{\rm aux} .
\]
Choose uniformly between the measurements whose projections for outcome $1$
are $\Pi'$ and $(2\Pi-I)\Pi'(2\Pi-I)$. The off-diagonal blocks cancel in the average,
\[
 \frac{\Pi'+(2\Pi-I)\Pi'(2\Pi-I)}{2}
 =\Pi\Pi'\Pi+(I-\Pi)\Pi'(I-\Pi).
\]
The subspace with $\mathrm{aux}=0$ is invariant under this average, and the restriction
to that subspace is $M_1$. On input $\varrho\otimes\prj0_{\rm aux}$, the probability
of obtaining $p$ in the projective implementation is therefore
\[
 \tr\big((\Pi_p\otimes\prj0_{\rm aux})(\varrho\otimes\prj0_{\rm aux})\big)=\tr(\Pi_p\varrho).
\]

\paragraph{Computing the estimate.}
Initialize a selector qubit $w$ to $\ket+$ and put
\[
 m=\lceil\eta^{-2}\rceil\lceil\log_2(4/\delta)\rceil,\qquad b_0=0 .
\]
In each round $i=1,\ldots,m$, use $w$ to control the choice of measurement,
then measure $w$ in the $\{\ket+,\ket-\}$ basis with $\ket-$ labelled $1$.
The projections for outcome~$1$, in order, are
\[
 \Lambda_{2i-1}=\sum_{u=0}^1\prj u_w\otimes(2\Pi-I)^u\Pi'(2\Pi-I)^u,
 \qquad
 \Lambda_{2i}=\prj-_w\otimes I.
\]
Reuse $w$, the input and $\mathrm{aux}$ throughout. For $h=1,\ldots,2m$, record the
outcome in a fresh bit $b_h$ initialized to zero. The recording unitary acts by
\[
 \ket\psi\ket d\longmapsto
 (I-\Lambda_h)\ket\psi\ket d+\Lambda_h\ket\psi\ket{d\oplus1}
 \qquad (d\in\{0,1\}).
\]
Compute the fraction of changes in the recorded sequence,
\[
 \widehat p=\frac{1}{2m}\sum_{h=1}^{2m}(b_h\oplus b_{h-1}).
\]

\paragraph{Coherent implementation.}
In Zhandry's procedure~\cite[Section~6.2]{Zha20}, Step~4 fixes the estimate.
Step~5 acts only on the remaining state, so omitting it preserves the output law.
For odd $h$, apply $2\Pi-I$ controlled by $w$, then $U$,
$\mathsf{CNOT}_{\mathrm{out}\to b_h}$, $U^\dagger$ and the same controlled reflection.
For even $h$, apply $\mathsf H_w\,\mathsf{CNOT}_{w\to b_h}\,\mathsf H_w$.
The reflection checks only $\mathrm{aux}$. All advice remains part of the input.
The reversible sum uses $O(\log(m+1))$ bits for the count and denominator.
Keeping all records permits reversal of the entire circuit, which uses
$O(m)$ calls to $U$ and $U^\dagger$. The numerator is the integer count and
the denominator is $2m$. Both ceilings in the definition of $m$ are computable
by integer arithmetic, comparing with powers of two for the logarithm.
Since $m=O(\eta^{-2}(1+\log(1/\delta)))$, the circuit and its inverse have the
size asserted in Lemma~\ref{lem:api}.

\paragraph{Distribution of the recorded changes.}
We derive the output distribution using the two-dimensional calculation
in Zhandry's proof of Theorem~6.2~\cite[immediately after Claim~6.3]{Zha20}.
Put $\Pi_+=\prj+_w\otimes I$ and $\Lambda=\Lambda_1$.
Fix an orthonormal eigenbasis of $M_1$. For each basis vector $\ket v$
with eigenvalue $p$, set $\ket e=\ket+_w\ket v\ket0_{\rm aux}$. The average above gives
\[
 \Pi_+\Lambda\ket e
 =\ket+_w\otimes\frac{\Pi'+(2\Pi-I)\Pi'(2\Pi-I)}{2}\ket v\ket0_{\rm aux}
 =p\ket e .
\]
If $0<p<1$, then $\ket f=(\Lambda\ket e-p\ket e)/\sqrt{p(1-p)}$ is a unit
vector orthogonal to the range of $\Pi_+$. Since $\Lambda^2=\Lambda$, on
the ordered basis $\ket e,\ket f$ we have
\[
 \Lambda=\begin{pmatrix}
 p&\sqrt{p(1-p)}\\ \sqrt{p(1-p)}&1-p
 \end{pmatrix},\qquad
 I-\Pi_+=\begin{pmatrix}0&0\\0&1\end{pmatrix}.
\]
The squared overlaps of the two measurement bases give the same transition
matrix in either direction. In bit order $0,1$ it is
\[
 \begin{pmatrix}1-p&p\\p&1-p\end{pmatrix}.
\]
Use the row for the previous bit, starting at $\ket e$ with $b_0=0$.
After any positive-probability history the last outcome specifies the state
in this plane up to phase. Thus each
change has conditional probability $p$ regardless of the earlier changes.
For $k\in\{0,\ldots,2m\}$ the $\binom{2m}{k}$ possible sets of change positions give
\[
 \Pr\!\left[\widehat p=\frac{k}{2m}\,\middle|\,p_\star=p\right]
 =\binom{2m}{k}p^k(1-p)^{2m-k}.
\]
At $p=0,1$ the invariant space is a line and $\widehat p=p$ with certainty.

The planes (or lines) for distinct basis vectors are orthogonal, even for
repeated eigenvalues. Indeed $\langle e_i|\Lambda|e_j\rangle=p_j\delta_{ij}$,
and $\Lambda^2=\Lambda$ also gives
$\langle\Lambda e_i|\Lambda e_j\rangle=p_j\delta_{ij}$, with
$p_j$ the probability for the $j$th vector and $\delta_{ij}$ the Kronecker delta.
Each record therefore has probability equal to the mixture of the conditional
probabilities, with weights $\tr(\Pi_p\varrho)$ by linearity. Recording
coherently retains these probabilities because the histories occupy orthogonal
basis states. Finally Hoeffding's inequality gives
\[
 \Pr[|\widehat p-p|\ge\eta\mid p_\star=p]\le2e^{-4m\eta^2}\le\delta .
\]
This proves~\eqref{eq:api-law} and~\eqref{eq:api-tail}.

\end{proof}

\end{document}